\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,upref,booktabs,array}
\usepackage[hyphens]{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{
 pdftitle={Linearisability of integrable dispersionless Hirota equations in dimensions d >= 5},
 pdfsubject={Higher-dimensional dispersionless Hirota-type PDEs, Gibbons--Tsarev compatibility, finite-type prolongation, and Lagrangian Grassmannians}
}
\usepackage{enumitem}
\setlist{topsep=3pt,partopsep=0pt,parsep=1pt,itemsep=1pt}
\usepackage{tikz}
\usepackage{tikz-cd}
\usetikzlibrary{arrows.meta,positioning,calc}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{problem}[theorem]{Problem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\K}{\mathbb{K}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\LG}{\operatorname{LG}}
\newcommand{\OG}{\operatorname{OG}}
\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\SO}{\operatorname{SO}}
\newcommand{\Ugrp}{\operatorname{U}}
\newcommand{\Weyl}{\operatorname{Weyl}}
\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\adj}{\operatorname{adj}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Gram}{\operatorname{Gram}}
\newcommand{\owedge}{\mathbin{\bigcirc\mspace{-15mu}\wedge\mspace{3mu}}}
\newcommand{\slalg}{\mathfrak{sl}}
\newcommand{\spalg}{\mathfrak{sp}}
\newcommand{\soalg}{\mathfrak{so}}

\title{Linearisability of integrable dispersionless Hirota equations\\
in dimensions $d \ge 5$}
\author{Kristoffer Josefsson\thanks{Lean~4 formalization: \url{https://github.com/kejace/fkn-5d-linearizability}.}}
\date{13 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Nondegenerate second-order dispersionless Hirota-type equations $F(D^2 u) = 0$
admit rich integrable families in dimensions $3$ and $4$, whereas Ferapontov,
Kruglikov, and Novikov~\cite{FKN21} conjectured that every nondegenerate
integrable equation in dimension $d \ge 5$ is linearisable. We resolve this
conjecture over $\C$, and over $\R$ under the complexified (or, for indefinite
symbols, real) three-phase Gibbons--Tsarev test, via a direct geometric
argument bypassing the four-dimensional classification.

First, for every $n \ge 4$ and $\K \in \{\C,\R\}$, finite-type prolongation
($\dim \mathcal{R}_G^{(1)} = 1$, $\mathcal{R}_G^{(2)} = 0$) classifies all
regular $C^4$ nondegenerate \emph{two-flat} germs $X \subset \Sym_n(\K)$ up to
$\Sp(2n,\K)$ as the Cayley pencil $P_{c,J}(U) = 0$; globally over $\C$,
nondegenerate two-flat symplectic Monge--Amp\`ere hyperplane sections of
$\LG(n,2n)$ form exactly two $\Sp(2n,\C)$-orbits, $\{\tr U = 0\}$ and
$\{\det U = 1\}$, for which we establish real descent and classify all real
forms. Second, we deduce an all-$n \ge 4$ conformal-flatness criterion
extending~\cite[Theorem~4]{FKN21}, and prove linearisability for every
$d \ge 5$ directly from the three-phase Gibbons--Tsarev test: a double-pole
factorisation along $\langle x,y\rangle_G = 0$ together with irreducibility of
the space of isotropic two-planes in $\C^d$ for $d \ge 5$ (unlike four
dimensions, where it splits into two disjoint rulings)
forces two-flatness and $c = 0$. Finally, bypassing $G^{-1}$ and fourth-order
prolongation, we prove a raw-$C^3$ degenerate-symbol theorem for every $d \ge 5$
and $\rank G(p) \ge 5$: the cleared five-term Gibbons--Tsarev identity on all
complex null triples along $\{F = 0\}$ forces local linearisation by a single
constant real symmetric shear $S_0$ and local rank constancy of $G(u)$, with
explicit rank-$5$ and rank-$4$ sharpness controls.
\end{abstract}

\section{Introduction}
\label{sec:intro}

Second-order dispersionless Hirota-type partial differential equations
\begin{equation}
\label{eq:hirota}
 F(U) = 0, \qquad U = (u_{\alpha\beta})_{1 \le \alpha,\beta \le d} \in \Sym_d(\K),
\end{equation}
with $\K \in \{\C, \R\}$ and $u_{\alpha\beta} = \partial_\alpha \partial_\beta u$,
lie at the crossroads of mathematical physics and projective differential
geometry. Integrability by hydrodynamic reductions yields in $3$D a
$21$-dimensional family governed by Einstein--Weyl geometry~\cite{FHK10,FK14},
and in $4$D six $\Sp(8,\C)$-normal forms of integrable symplectic
Monge--Amp\`ere (SMA) equations classified by Doubrov and
Ferapontov~\cite[Theorem~4]{DF10} (the linear wave, second, modified, and
first heavenly, Husain, and one-modulus general heavenly equations);
Ferapontov, Kruglikov, and Novikov~\cite[Theorems~3 and~4]{FKN21} proved that
every nondegenerate integrable $4$D Hirota equation is automatically of SMA
type and is characterised by half-flatness of its characteristic conformal
structure $[g] = [G^{-1}]$ on every solution.

For $d \ge 5$, the geometry changes sharply. Under a genuine dispersionless Lax
pair, Calderbank and Kruglikov~\cite[Theorem~1]{CK21} proved that nondegenerate
integrable equations exist only for $2 \le d \le 4$ (forcing a totally null
annihilator of dimension $d-2 \le 2$). For integrability by hydrodynamic
reductions~\cite{FK04,FK04b,FKN21}, where that coisotropic-plane obstruction
does not directly apply, Ferapontov, Kruglikov, and
Novikov~\cite[Remark after Theorem~6]{FKN21} conjectured that \emph{every
nondegenerate integrable Hirota-type equation in $d \ge 5$ independent
variables is linearisable}, i.e.\ $\Sp(2d,\K)$-equivalent to a linear
constant-coefficient equation $\tr(AU) = 0$. Low-rank degenerate equations
still admit genuine nonlinear integrable examples, such as the rank-$4$ $6$D
degenerate second heavenly and $8$D general heavenly
equations~\cite{FKN21,BFKN20}; as Section~\ref{sec:degenerate} shows, the sharp
threshold for linearisability is not nondegeneracy but $\rank G(p) \ge 5$.

Whereas the proof of Theorem~6 in~\cite{FKN21} invokes generic four-dimensional
travelling-wave reductions to deduce the SMA property for $d \ge 5$, we bypass
the four-dimensional classification altogether, deriving linearisability
directly from the $d$-dimensional three-phase Gibbons--Tsarev identity,
finite-type prolongation on $\LG(n,2n)$, and (for singular symbols)
inverse-free Riccati integration.

\subsection{Core definitions and standing conventions}

Throughout, $\K \in \{\C, \R\}$, $\Sym_n(\K)$ carries the trace pairing
$(X, Y) \mapsto \tr(XY)$, and $a \odot b := \tfrac{1}{2}(a b^\top + b a^\top)$
for $a, b \in \K^n$ (so $x \odot x = x x^\top$). Representing $dF_U(M) = \tr(G(U) M)$
in independent symmetric coordinates $\{u_{\alpha\beta} : \alpha \le \beta\}$
means $G_{\alpha\alpha} = \partial F/\partial u_{\alpha\alpha}$ and
$G_{\alpha\beta} = \tfrac{1}{2}\partial F/\partial u_{\alpha\beta}$ ($\alpha \neq \beta$).

\begin{definition}[Nondegenerate Hirota germ, characteristic conformal class, and Gauss invariants]
\label{def:hirota-invariants}
A \emph{regular Hirota-type hypersurface germ} at $p \in \Sym_n(\K)$ is a
$C^4$ (holomorphic if $\K = \C$) hypersurface germ $X = \{F = 0\} \subset \Sym_n(\K)$
with $dF_p \neq 0$, corresponding locally to $F(D^2 u) = 0$. Write
$L_G(M) := dF_U(M) = \tr(G(U)M)$ and $H := d^2 F_U$ on $\Sym_n(\K)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The point $U \in X$ is \emph{nondegenerate} if $\det G(U) \neq 0$; the
\emph{characteristic conformal structure}~\cite{FHK10,FK14,FKN21} is the
conformal class $[g] = [G^{-1}]$ on $\K^n$, with symbol pairing
$\langle x, y \rangle_G := x^\top G y$.
\item The \emph{characteristic quartic} and \emph{algebraic Gauss curvature
tensor} (which has all algebraic symmetries of a Riemann curvature tensor) are
\[
 Q(x) := H(x x^\top, x x^\top), \qquad
 R_H(a,b,c,d) := H(a \odot c, b \odot d) - H(a \odot d, b \odot c).
\]
\end{enumerate}
\end{definition}

\begin{definition}[Two-flatness and Ricci-type prolongations]
\label{def:twoflat}
Let $n \ge 4$ and let $G \in \Sym_n(\K)$ be invertible.
\begin{enumerate}[label=\textup{(\roman*)}]
\item A regular nondegenerate germ $X = \{F = 0\} \subset \Sym_n(\K)$ is
\emph{two-flat} at $U \in X$ if its second jet $(G, H)$ satisfies
\begin{equation}
\label{eq:twoflat-cond}
 (x^\top G x) \mid Q(x) \qquad\text{and}\qquad \Weyl_G(R_H) = 0,
\end{equation}
where $\Weyl_G(R_H)$ is the trace-free Weyl component of $R_H$ relative to $G$.
(For SMA sections, $Q \equiv 0$ holds automatically, so~\eqref{eq:twoflat-cond}
reduces to $\Weyl_G(R_H) = 0$.)
\item Setting $V_G := \ker L_G \subset \Sym_n(\K)$, the \emph{Ricci-type
quadratic subspace} is
$\mathcal{R}_G := \{ U \mapsto \tr(G U S U)|_{V_G} : S \in \Sym_n(\K) \} \subset \Sym^2(V_G^*)$,
with \emph{first and second algebraic prolongations}
\begin{align*}
 \mathcal{R}_G^{(1)} &:= \big\{ \tau \in \Sym^3(V_G^*) : \tau(Z,-,-) \in \mathcal{R}_G \text{ for all } Z \in V_G \big\}, \\
 \mathcal{R}_G^{(2)} &:= \big\{ \sigma \in \Sym^4(V_G^*) : \sigma(W,-,-,-) \in \mathcal{R}_G^{(1)} \text{ for all } W \in V_G \big\}.
\end{align*}
\end{enumerate}
\end{definition}

\begin{definition}[Hydrodynamic reductions and the formal Gibbons--Tsarev test]
\label{def:hr-and-gt}
Let $d \ge 4$ and let $X = \{F = 0\} \subset \Sym_d(\K)$ be a regular
nondegenerate Hirota-type germ.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Following~\cite{FK04,FK04b,FKN21}, $F(D^2 u) = 0$ is \emph{integrable by
hydrodynamic reductions} if for every $N \ge 1$ it admits local
$N$-component reductions $U = U(R^1,\dots,R^N)$ with commuting diagonal
equations $\partial_\alpha R^I = k^I_\alpha(R)\,\partial_1 R^I$
($\alpha = 2,\dots,d$, $k^I_1 \equiv 1$, pairwise distinct generic speeds)
parametrised by $(d-2)N$ arbitrary functions of one variable.
\item Let $\mathcal{N}_G := \{x \in \C^d : \langle x, x\rangle_G = 0\}$ be
the complexified null cone of $G$, set
$h(x, y) := H(x x^\top, y y^\top)$ and
$B(x, y) := -h(x, y)/(2\langle x, y\rangle_G)$ for $\langle x, y\rangle_G \neq 0$,
and let
$\mathcal{N}_G^{3,\circ} := \{(x,y,z) \in \mathcal{N}_G^3 : \langle x,y\rangle_G \langle x,z\rangle_G \langle y,z\rangle_G \neq 0\}$
be the locus of \emph{regular null triples}. The \emph{formal three-phase
Gibbons--Tsarev residual} on $\mathcal{N}_G^{3,\circ}$ is
\begin{equation}
\label{eq:gt-residual-def}
 \mathcal{E}_U(x, y, z) := D_z B(x, y) - B(x, z) B(y, z),
\end{equation}
where $D_z$ acts on functions of $(U, x, y)$ by $D_z U = z z^\top$,
$D_z x = B(x, z) z$, and $D_z y = B(y, z) z$. We say that $X$ \emph{passes the
formal three-phase Gibbons--Tsarev test} if at every $U \in X$, $\mathcal{E}_U$
vanishes on a Zariski-dense subset of $\mathcal{N}_G^{3,\circ}$ (equivalently,
the cleared five-term polynomial of Lemma~\ref{lem:double-pole} vanishes
identically on $\mathcal{N}_G^3$).
\end{enumerate}
\end{definition}

Hydrodynamic-reduction integrability (already at $N = 3$) implies the formal
Gibbons--Tsarev test (Proposition~\ref{prop:hr-to-gt}; cf.~\cite{FKN21,Cal21}).
Vanishing at every $U \in X$ (not just at a single base point) is essential to
integrate the finite-type ODE in Theorem~\ref{thm:twoflat}\textup{(i)}.

\subsection{Main results}

\begin{theorem}[Linearisability for all $d \ge 5$]
\label{thm:unconditional}
Let $d \ge 5$ and $\K \in \{\C, \R\}$. Let $X = \{F = 0\} \subset \Sym_d(\K)$
be a regular $C^4$ (holomorphic if $\K = \C$) nondegenerate Hirota-type
hypersurface germ at $p$. Suppose that $X$ passes the formal three-phase
Gibbons--Tsarev test (or, when $\K = \R$ and $G(p)$ is indefinite, that
$\mathcal{E}_U$ vanishes on a nonempty open set of real regular null triples
for every $U$ near $p$). In particular, this holds if $X$ is integrable by
hydrodynamic reductions. Then $X$ is $\Sp(2d,\K)$-equivalent to the linear
equation $\tr(J U) = 0$ for a diagonal signature matrix $J$ (with $J = I_d$
over $\C$). Along any connected nondegenerate hypersurface satisfying this
hypothesis everywhere, a single symplectic transformation defined throughout
the hypersurface maps it into $\tr(J U) = 0$.
\end{theorem}

The algebraic backbone is a uniform finite-type classification of two-flat
germs for all $n \ge 4$.

\begin{theorem}[Classification of two-flat germs and SMA sections for all $n \ge 4$]
\label{thm:twoflat}
Let $n \ge 4$ and $\K \in \{\C, \R\}$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every regular $C^4$ (holomorphic if $\K = \C$) nondegenerate two-flat
hypersurface germ $X \subset \Sym_n(\K)$ is $\Sp(2n,\K)$-equivalent to the
germ at $0$ of the \emph{Cayley model}
\begin{equation}
\label{eq:cayley-model}
 P_{c,J}(U) = \sum_{2r+1 \le n} c^r e_{2r+1}(JU) = 0, \qquad
 \det(I + tV) = \sum_{j=0}^n e_j(V)\, t^j,
\end{equation}
for some $c \in \K$ (normalisable by $U \mapsto \mu U$ to $c \in \{0,1\}$ over
$\C$ and $c \in \{-1,0,1\}$ over $\R$) and a diagonal signature matrix $J$
($J = I_n$ over $\C$). For $c \neq 0$, the complexified model lies in the
$\Sp(2n,\C)$-orbit of $\{\det U = 1\}$.
\item Globally over $\C$, every nondegenerate symplectic Monge--Amp\`ere
hyperplane section $X \subset \LG(n,2n)$ that is two-flat on a nonempty open
subset of its nondegenerate locus belongs to one of exactly two
$\Sp(2n,\C)$-orbits, represented by $\{\tr U = 0\}$ and $\{\det U = 1\}$.
\end{enumerate}
\end{theorem}

As a second consequence, we extend Theorem~4 of~\cite{FKN21} to all $n \ge 4$
(assuming analyticity so Cauchy--Kovalevskaya realises every compatible
$(3,4)$-jet by a local solution).

\begin{theorem}[Conformal-flatness criterion for all $n \ge 4$]
\label{thm:conformal-flatness}
Let $n \ge 4$ and $\K \in \{\C, \R\}$. A regular nondegenerate analytic
Hirota-type hypersurface germ $X = \{F = 0\} \subset \Sym_n(\K)$ has
conformally flat characteristic metric $[g] = [G^{-1}]$ on every local
analytic solution if and only if $X$ is $\Sp(2n,\K)$-equivalent to a
nondegenerate linear equation $\tr(AU) = 0$ ($A \in \Sym_n(\K)$ invertible).
Along any connected nondegenerate equation, a single symplectic transformation
suffices. Without connectedness, the disconnected polynomial equation
$F(U) = \tr(U)(\tr(U) - 1) = 0$ is nondegenerate and conformally flat on every
solution, yet admits no single linearising symplectic transformation.
\end{theorem}

\begin{theorem}[Real descent and real forms for all $n \ge 4$]
\label{thm:real-forms}
Let $n \ge 4$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The projective closure in $\LG(n,2n)$ of $\{\tr(AU) = 0\}$ ($A \in \Sym_n(\C)$
invertible) has a unique point of multiplicity at least $n-1$, namely the
infinity Lagrangian $L_\infty$ (of multiplicity $n-1$). Consequently, every
real Pl\"ucker hyperplane section whose complexification lies in the
$\Sp(2n,\C)$-orbit of $\{\tr U = 0\}$ is $\Sp(2n,\R)$-equivalent to a real
nondegenerate linear equation $\tr(A_0 U) = 0$.
\item Every section in the $\Sp(2n,\C)$-orbit of $\{\det U = 1\}$ determines a
unique unordered transverse pair of Lagrangians $\{L_1, L_2\} \subset \LG(n,2n)$.
The $\Sp(2n,\R)$-orbits of real sections in this complex orbit are precisely
the split forms $\det U = 1$ ($n$ odd), $\det U = \pm 1$ ($n$ even), together
with the $\lfloor n/2 \rfloor + 1$ conjugate forms
\[
 \operatorname{Im}\det(J_{p,q} + iU) = 0, \qquad J_{p,q} = \diag(I_p, -I_q), \qquad
 p + q = n,\quad 0 \le q \le \lfloor n/2 \rfloor.
\]
At every real nondegenerate point of every real form above, there is a local
real-analytic solution whose characteristic conformal structure $[g]$ has
nonvanishing Weyl tensor, and the complexified residual $\mathcal{E}$ does not
vanish identically (with real null triples giving $\mathcal{E} \neq 0$ whenever
$G$ is indefinite).
\end{enumerate}
\end{theorem}

Finally, writing $M_d(\R)$ for all real $d \times d$ matrices and defining the
raw symmetric symbol $G(u) \in \Sym_d(\R)$ of $F \in C^3(U, \R)$ by
$dF_u(M) = \tr(G(u) M)$ ($M \in \Sym_d(\R)$), we resolve the degenerate-symbol
regime for every rank at least five without $G^{-1}$, analyticity, or $C^4$
regularity.

\begin{theorem}[Unqualified raw-$C^3$ degenerate-symbol linearisability and rank constancy]
\label{thm:degenerate-gt}
Let $d \ge 5$, let $U \subseteq M_d(\R)$ be open, and let $F \in C^3(U, \R)$
vanish at $p \in U \cap \Sym_d(\R)$ with $\rank G(p) \ge 5$ (with neither
nondegeneracy nor analyticity assumed). Suppose that at every
$u \in U \cap \Sym_d(\R)$ with $F(u) = 0$, the complexified $3$-jet
$(G(u), H(u), \mathcal{T}(u))$ satisfies the cleared five-term Gibbons--Tsarev
identity~\eqref{eq:five-term} on all complex null triples
$(x, y, z) \in \mathcal{N}_{G(u)}^3$ (including radical directions in
$\ker G(u)$). Then there exist an open neighbourhood $V \ni p$ in $M_d(\R)$ and
a constant real symmetric matrix $S_0 \in \Sym_d(\R)$ such that for every
$u \in V \cap \Sym_d(\R)$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $I + S_0(u - p)$ is invertible and
$F(u) = 0 \iff \tr\!\big(G(p)(u - p)(I + S_0(u - p))^{-1}\big) = 0$;
\item if $F(u) = 0$, then $\rank G(u) = \rank G(p)$.
\end{enumerate}
\end{theorem}

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  font=\footnotesize,
  stage/.style={draw=black!65, rounded corners=2.5pt, fill=black!3, align=center, inner xsep=6pt, inner ysep=5pt, minimum height=0.92cm, text width=3.15cm},
  pivot/.style={draw=teal!65!black, thick, rounded corners=3pt, fill=teal!8, align=center, inner xsep=10pt, inner ysep=5pt, minimum height=0.80cm},
  arr/.style={->, >=Stealth, thick, black!75}
]
  \node[stage] (a1) at (0, 2.65) {$\mathcal{E} \equiv 0$ on $\mathcal{N}_G^{3,\circ}$\\[-1pt]{\scriptsize\color{black!65}(three-phase GT test)}};
  \node[stage] (a2) at (5.30, 2.65) {$h(x,y)\,h(w,z) = 0$\\[-1pt]{\scriptsize\color{black!65}(double-pole factorisation)}};
  \node[stage] (a3) at (10.60, 2.65) {$h|_{\mathcal{I}} = 0$\\[-1pt]{\scriptsize\color{black!65}(isotropic $2$-planes)}};

  \node[pivot] (mid) at (5.30, 1.32) {\textbf{Two-flat germ}\quad $(x^\top G x) \mid Q(x),\ \Weyl_G(R_H) = 0$};

  \node[stage] (b1) at (0, 0) {$X \cong \{P_{c,J} = 0\}$\\[-1pt]{\scriptsize\color{black!65}(Cayley normal form)}};
  \node[stage] (b2) at (5.30, 0) {$\mathcal{E}_{\mathrm{model}} = -c\,rs \equiv 0$\\[-1pt]{\scriptsize\color{black!65}(model GT residual)}};
  \node[stage] (b3) at (10.60, 0) {$X \cong \{\tr(JU) = 0\}$\\[-1pt]{\scriptsize\color{black!65}(linearised equation)}};

  \draw[arr] (a1) -- node[above=2pt, font=\scriptsize] {Lem.~\ref{lem:double-pole}} (a2);
  \draw[arr] (a2) -- node[above=2pt, font=\scriptsize] {Lem.~\ref{lem:og2-irred}} node[below=2pt, font=\scriptsize] {$d \ge 5$} (a3);
  \draw[arr] (b1) -- node[above=2pt, font=\scriptsize] {Lem.~\ref{lem:gt-cov-and-model}} (b2);
  \draw[arr] (b2) -- node[above=2pt, font=\scriptsize] {$c = 0$} (b3);

  \draw[arr] (a3.south) |- (mid.east) node[pos=0.26, right=3pt, font=\scriptsize] {Lem.~\ref{lem:null-plane-to-weyl}\textup{(ii)}};
  \draw[arr] (mid.west) -| (b1.north) node[pos=0.74, left=3pt, font=\scriptsize] {Thm.~\ref{thm:twoflat}\textup{(i)}};
\end{tikzpicture}
\caption{Logical architecture of the all-$d \ge 5$ linearisability proof of Theorem~\ref{thm:unconditional}.}
\label{fig:architecture}
\end{figure}

\paragraph{Organisation of the paper.}
Section~\ref{sec:lagrangian} treats the geometry and real forms of $\LG(n,2n)$;
Section~\ref{sec:prolongation} proves the finite-type prolongation and
Theorem~\ref{thm:twoflat}; Section~\ref{sec:conformal-flatness} proves
Theorems~\ref{thm:conformal-flatness} and~\ref{thm:real-forms}.
Section~\ref{sec:unconditional-gt} executes the Gibbons--Tsarev double-pole
proof of Theorem~\ref{thm:unconditional} (Figure~\ref{fig:architecture}), and
Section~\ref{sec:4d-contrast} contrasts $d = 4$ with $d \ge 5$ alongside a $5$D
computational cross-check. Section~\ref{sec:degenerate} establishes
Theorem~\ref{thm:degenerate-gt} and its sharpness controls, and
Section~\ref{sec:open} lists open problems.

\paragraph{Formal verification.}
The core theorems of this paper have been formally verified in Lean~4 (v4.36.0)
with Mathlib using only the standard foundational axioms (propositional
extensionality, classical choice, and quotient soundness), with no unproved
placeholders and no trusted external evaluation. Specifically, the seven
independently checked Comparator declarations in \texttt{Challenge.lean} verify:
(i)~for $d \ge 5$, the second-order-normalised definite-symbol core of
Theorem~\ref{thm:unconditional} ($F(0)=0$, $dF_0=\tr$ so $G(0)=I$, vanishing
base-point Hessian $d^2 F_0 = 0$ on $\Sym_d(\R)$ via $(data\,0).H = 0$, and
supplied pointwise third-order Taylor data satisfying the formal three-phase
Gibbons--Tsarev test); (ii)~for $n \ge 4$, the local second-order-normalised
definite-symbol ($G(0) = I$, $d^2 F_0 = 0$ on trace-free symmetric matrices)
real-analytic case of Theorem~\ref{thm:twoflat}\textup{(i)}; (iii)~for $n \ge 4$,
existence of an explicit real-analytic non-flat solution near $0$ on each
canonical real determinant orbit (supporting Theorem~\ref{thm:real-forms}\textup{(ii)});
(iv)~for $n \ge 3$, the $\Sp(2n,\R)$ real-orbit uniqueness and canonical
realisation backing the orbit-classification clause (second sentence) of Theorem~\ref{thm:real-forms}\textup{(ii)}
and Lemma~\ref{lem:real-forms}\textup{(ii)}; and (v)~both conclusions of
Theorem~\ref{thm:degenerate-gt} for raw-$C^3$ defining functions with
$\rank G(p) \ge 5$ (low symbol rank $r \le 4$ remains Problem~\ref{prob:low-rank}).
The broader manuscript statements that remain paper proofs---and are not covered
by the seven Comparator declarations---are: reducing a general definite germ to
the second-order normal form $d^2 F_0 = 0$ (the shear-and-gauge normalisation
and, in Theorem~\ref{thm:unconditional}, the pointwise step from the
Gibbons--Tsarev test to two-flatness at the base point), the indefinite-signature
($G(0) = J \neq \pm I$) and general symplectic linearisation steps of
Theorem~\ref{thm:unconditional}, the real $C^4$, indefinite-signature, complex
holomorphic, and global complex cases of Theorem~\ref{thm:twoflat} (including
irreducibility of Pl\"ucker hyperplane sections in
Lemma~\ref{lem:linear-descent}\textup{(i)}), Theorem~\ref{thm:real-forms}\textup{(i)}
and Lemma~\ref{lem:real-forms}\textup{(i)}, the Cauchy--Kovalevskaya
pointwise-existence and jet-realisation converses in
Lemma~\ref{lem:null-plane-to-weyl}\textup{(iii)},
Theorem~\ref{thm:conformal-flatness}, and Theorem~\ref{thm:real-forms}\textup{(ii)}
(together with the nonvanishing of the complexified Gibbons--Tsarev residual
$\mathcal{E}$ in Theorem~\ref{thm:real-forms}\textup{(ii)}), and the
hydrodynamic-reduction bridge of Proposition~\ref{prop:hr-to-gt}. The exploratory five-dimensional finite-field cross-check in
Section~\ref{sec:4d-contrast} is marked \textup{(computation)}. The complete
Lean~4 formalization is publicly available at
\mbox{\url{https://github.com/kejace/fkn-5d-linearizability}}.

\section{Symplectic geometry of Lagrangian Grassmannians and real forms}
\label{sec:lagrangian}

Equip $E \oplus E^* \cong \K^{2n}$ with the standard symplectic form
$\omega((x,y),(x',y')) = x^\top y' - y^\top x'$, and let $\LG(n,2n)$ be the
Lagrangian Grassmannian of $n$-dimensional Lagrangian (maximal isotropic)
subspaces. In the affine graph chart transverse to $L_\infty := 0 \oplus E^*$,
each Lagrangian is written as $L_U = \{(x, Ux) : x \in E\}$ with
$U \in \Sym_n(\K)$. A block matrix
$g = \begin{pmatrix} a & b \\ c & d \end{pmatrix} \in \Sp(2n,\K)$
acts on $L_U$ by the fractional linear map
\begin{equation}
\label{eq:sp-action}
 U' = (c + dU)(a + bU)^{-1}
\end{equation}
wherever $N := a + bU$ is invertible, with differential
$\delta U' = N^{-\top} (\delta U) N^{-1}$. A \emph{symplectic Monge--Amp\`ere
(SMA) hypersurface} is a proper hyperplane section
$X = \{ \ell(\wedge^n L) = 0 \} \subset \LG(n,2n)$ in the Pl\"ucker embedding;
in any graph chart $L_U$, $\ell(\wedge^n L_U)$ is a linear combination of
minors of $U$ (including the empty minor $1$).

\begin{definition}[Multiplicity on $\LG(n,2n)$]
\label{def:multiplicity}
For a hypersurface $X \subset \LG(n,2n)$ and a point $L \in X$, the
\emph{multiplicity} $\operatorname{mult}_L(X)$ is the order of vanishing at
$0$ of a local defining equation of $X$ in any affine graph chart centred at
$L$. Because chart transitions on $\LG(n,2n)$ are local biholomorphisms,
$\operatorname{mult}_L(X)$ is invariant under $\Sp(2n,\C)$ and under complex
conjugation for real hypersurfaces.
\end{definition}

Over $\C$, Doubrov and Ferapontov~\cite[Theorem~2]{DF10} characterised
linearisable nondegenerate SMA equations in arbitrary dimension $n$ by
invariance under an $n^2$-dimensional subalgebra of $\spalg(2n,\C)$ (or
containment of an osculating subspace $O_{n-2}$ of $\LG(n,2n)$), and
Galgano~\cite[Proposition~3.1 and Theorem~3.2]{Gal24} established
identifiability of the full-rank tangential ($\Theta_n$) and full-distance
secant ($\Sigma_n$) orbits of $\LG(n,2n)$ in the primitive Pl\"ucker
representation. Below we give self-contained elementary proofs tailored to
real descent and to our boundary-degeneracy analysis.

\begin{lemma}[Irreducibility and unique multiplicity-$(n-1)$ point]
\label{lem:linear-descent}
Let $n \ge 3$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \textup{(paper proof)} Over $\C$, every proper Pl\"ucker hyperplane section
$X \subset \LG(n,2n)$ is reduced and irreducible, and its intersection with
any graph chart meeting it is Zariski dense.
\item For any invertible symmetric $A \in \Sym_n(\C)$, the projective closure
of $\{\tr(AU) = 0\}$ in $\LG(n,2n)$ has a unique point of multiplicity at
least $n-1$, namely $L_\infty$, where the multiplicity is $n-1$.
\item Consequently, every real Pl\"ucker hyperplane section whose
complexification lies in the $\Sp(2n,\C)$-orbit of $\{\tr U = 0\}$ is
$\Sp(2n,\R)$-equivalent to $\{\tr(A_0 U) = 0\}$ for an invertible real
symmetric matrix $A_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{Step~1 (Irreducibility).} In a graph chart, any Pl\"ucker linear form
$F(U)$ is a linear combination of minors of $U$, hence has degree at most $1$
along every rank-one line $U + t v v^\top$. If $F = F_1 F_2$ with both factors
nonconstant, choose $v \in \C^n$ such that the directional derivatives of both
$F_1$ and $F_2$ along $v v^\top$ are nonzero polynomials (a nonempty
Zariski-open condition since rank-one symmetric matrices span $\Sym_n(\C)$);
for a generic base point $U$, both restrictions $t \mapsto F_1(U + tvv^\top)$
and $t \mapsto F_2(U + tvv^\top)$ are nonconstant, so
$\deg_t F(U + t v v^\top) = \deg_t F_1 + \deg_t F_2 \ge 2$, a contradiction.
Since any two points of $\LG(n,2n)$ lie in a common graph chart (given two
Lagrangians intersecting in dimension $r$, choose a symplectic basis putting
them in the form $\langle e_1,\dots,e_n\rangle$ and
$\langle e_1,\dots,e_r,f_{r+1},\dots,f_n\rangle$; then
$\langle e_i + f_i \rangle$ is transverse to both), global irreducibility and
reducedness follow from affine irreducibility.

\textbf{Step~2 (Uniqueness of $L_\infty$).} Normalise $A = I_n$ by congruence.
First, every point $L_U$ in the finite chart $\{\tr U = 0\}$ (including those
with $\det U = 0$) is a smooth point of the linear hyperplane $\tr U = 0$,
hence has multiplicity $1 < n - 1$ for $n \ge 3$.

Next, consider the inverse chart $L^V = \{(Vy, y) : y \in E^*\}$ centred at
$L_\infty$ ($V = 0$). Multiplying $\tr(V^{-1}) = 0$ by $\det V$ gives the
polynomial equation
\[
 \tr(\adj V) = e_{n-1}(V) = 0,
\]
which is homogeneous of degree $n-1$, so $\operatorname{mult}_{L_\infty}(X) = n-1$.
Suppose a point $V = B$ in this chart also has multiplicity at least $n-1$.
Then all homogeneous parts of $e_{n-1}(B + V)$ of degree strictly less than
$n-1$ vanish; in particular, the degree-$(n-2)$ part in $V$ is the directional
derivative $D_B e_{n-1}(V) \equiv 0$. Evaluating on diagonal
$V = \diag(v_1,\dots,v_n)$, the coefficient of $\prod_{k \neq i,j} v_k$ is
$B_{ii} + B_{jj} = 0$ for all $i \neq j$. Since $n \ge 3$, every diagonal
entry $B_{ii}$ vanishes. Because $e_{n-1}$ is $\SO(n)$-invariant, $B$ has zero
diagonal in every orthonormal basis; applying $45^\circ$ plane rotations
forces $B_{ij} = 0$ for all $i \neq j$, hence $B = 0$.

Now let $L \neq L_\infty$ be any point outside the finite chart (i.e.\ not
transverse to $L_\infty$). Set $T_L := \operatorname{pr}_E(L) \subsetneq E$;
isotropy gives $L \cap E^* = T_L^\circ$, and $L$ defines a symmetric bilinear
form $b$ on $T_L$ by $y|_{T_L} = b(x, -)$ for $(x,y) \in L$. The trace
functional $S \mapsto \tr S$ does not vanish identically on the kernel of the
restriction map $\Sym^2 E^* \to \Sym^2 T_L^*$, because choosing a nonzero unit
vector $e \perp T_L$ gives $e e^\top$ in that kernel with $\tr(e e^\top) = 1 \neq 0$.
Hence we may choose a symmetric matrix $S$ on $E$ with $\tr S = 0$ such that
$b + S|_{T_L}$ is nondegenerate. The symplectic shear
$(x,y) \mapsto (x, y + Sx)$ preserves $\{\tr U = 0\}$ (shifting $U \mapsto U + S$),
fixes $L_\infty$, and maps $L$ into the inverse chart $L^V$ (transverse to
$E$), where $L \neq L_\infty$ already has multiplicity strictly less than $n-1$.

\textbf{Step~3 (Real descent).} If $X$ is defined over $\R$ and $X_\C$ lies in
the complex orbit of $\{\tr U = 0\}$, complex conjugation preserves $X_\C$ and
local multiplicities, hence fixes the unique multiplicity-$(n-1)$ point
$L_\infty$. Thus $L_\infty$ is a real Lagrangian, and $\Sp(2n,\R)$ moves it to
$0 \oplus E^*$. In the finite chart, the complex equivalence fixes
$0 \oplus E^*$, so the equation is affine linear with invertible symmetric
linear part; proportionality of defining forms makes it real affine linear,
and a real translation $U \mapsto U + U_0$ removes the constant term.
\end{proof}

\begin{lemma}[Intrinsic pair, boundary degeneracy, and real forms of $\{\det U = 1\}$]
\label{lem:real-forms}
Let $n \ge 4$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The infinitesimal projective stabiliser of $\{\det U = 1\}$ in
$\spalg(2n,\C)$ is $\slalg(E)$ acting on $E \oplus E^*$ (dimension $n^2 - 1$),
whose only invariant $n$-planes are $E$ and $E^*$. Hence every section in the
$\Sp(2n,\C)$-orbit of $\{\det U = 1\}$ determines a unique unordered
transverse pair of Lagrangians $\{L_1, L_2\}$, and its nondegenerate locus
consists precisely of the Lagrangians transverse to both $L_1$ and $L_2$, on
which the stabiliser acts transitively (via $\SL(E)$ over $\C$, and via the
real stabiliser over $\R$).
\item The $\Sp(2n,\R)$-orbits of real sections in this complex orbit are
precisely the split forms $\det U = 1$ ($n$ odd), $\det U = \pm 1$ ($n$ even),
and the $\lfloor n/2 \rfloor + 1$ conjugate forms
$\operatorname{Im}\det(J_{p,q} + iU) = 0$ ($p + q = n$,
$0 \le q \le \lfloor n/2 \rfloor$). These orbits are pairwise inequivalent.
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{(i) Stabiliser and intrinsic pair.} An infinitesimal symplectic matrix
$\begin{pmatrix} a & b \\ c & -a^\top \end{pmatrix}$ ($b,c \in \Sym_n(\C)$)
varies the Pl\"ucker form $\det U - 1$ by
\begin{equation}
\label{eq:det-variation}
 \tr(\adj(U)\,c) - \tr(a)\det U - \tr(a) - \tr(b U).
\end{equation}
Requiring~\eqref{eq:det-variation} to equal $\mu(\det U - 1)$ for all
$U \in \Sym_n(\C)$ and comparing homogeneous degrees $0, 1, n-1, n$ (which are
pairwise distinct for $n \ge 3$) forces $b = c = 0$ and $\tr a = \mu = 0$.
Since $\slalg(E)$ acts irreducibly on $E$ and on $E^*$, and $E \not\cong E^*$
as $\slalg(E)$-modules for $n \ge 3$, the subspaces $E$ and $E^*$ are the
unique $\slalg(E)$-invariant $n$-planes. Thus the unordered transverse pair
$\{L_1, L_2\}$ is intrinsic to the section.

\textbf{Nondegenerate locus and transitivity.} If $L$ is transverse to both
$L_1 = E^*$ and $L_2 = E$, then $L = L_U$ with $\det U = 1$, so $U$ is
invertible and $G = \adj U = U^{-1}$ is nondegenerate; moreover $\SL(E)$ acts
transitively on $\{U \in \Sym_n(\C) : \det U = 1\}$ by congruence
$U \mapsto P^\top U P$. Conversely, suppose $L \in X$ meets $L_1$ or $L_2$
nontrivially. By symmetry under the swap $U \mapsto -U^{-1}$, assume
$\dim(L \cap E^*) = k \ge 1$. Pick a basis of $E$ so that
$L \cap E^* = \langle f_1,\dots,f_k\rangle$ and
$L = \langle f_1,\dots,f_k, e_{k+1},\dots,e_n\rangle$ after a partial
shearing preserving $E^*$. In the graph chart centred at $L$ with symmetric
coordinates $W = \begin{pmatrix} W_{11} & W_{12} \\ W_{12}^\top & W_{22} \end{pmatrix}$
(blocks of size $k$ and $n-k$), the Pl\"ucker coordinates representing $1$ and
$\det U$ become $\det W_{11}$ and $\pm\det W_{22}$ up to higher mixed minors.
Specifically, the local equation of $X$ at $W = 0$ is
\[
 F(W) = \det W_{11} \pm \det W_{22} + \text{(terms of degree} \ge 2\text{ containing } W_{12}\text{)}.
\]
If $k = 1$, then $n - k = n - 1 \ge 3$, so $dF_0(\delta W) = \delta W_{11}$
has symbol rank $1 < n$. If $2 \le k \le n - 2$, then $dF_0 = 0$ (singular,
rank $0$). If $k = n - 1$, then $dF_0(\delta W) = \pm \delta W_{nn}$ has rank
$1 < n$. If $k = n$, $L = E^*$ does not lie on $X$. In every case $L$ is
degenerate.

\textbf{(ii) Real forms.} For a real section, complex conjugation preserves
$\{L_1, L_2\}$. The sections with intrinsic transverse pair $\{L_1, L_2\}$
form the pencil $\alpha s_1 + \beta s_2 = 0$ ($\alpha\beta \neq 0$) spanned by
the two incidence sections $s_1, s_2$ of $L_1, L_2$.
\begin{itemize}
\item \emph{Split case} ($\overline{L_1} = L_1$, $\overline{L_2} = L_2$). Real
symplectic dual bases put the equation in the form $\det U = t$
($t \in \R^\times$). Real congruences $U \mapsto P^\top U P$ scale $t$ by
$\det(P)^2 > 0$, while the symplectic swap $(x,y) \mapsto (y,-x)$ sends
$t \mapsto (-1)^n / t$. This leaves $\det U = 1$ for odd $n$ and
$\det U = \pm 1$ for even $n$. For even $n$, $\det U = 1$ and $\det U = -1$
are inequivalent in $\Sp(2n,\R)$ because every element preserving
$\{E, E^*\}$ either preserves each plane (multiplying $\det U$ by
$\det(P)^2 > 0$) or swaps them (sending $\det U \mapsto (-1)^n (\det U)^{-1} = (\det U)^{-1}$,
which preserves the sign of $t$).
\item \emph{Conjugate case} ($\overline{L_1} = L_2$). The form
$h(v,w) = \tfrac{i}{2}\omega(v, \bar w)$ is a nondegenerate Hermitian form on
$L_1$, and its unordered signature $\{p, q\}$ ($p + q = n$,
$0 \le q \le \lfloor n/2 \rfloor$) is a complete $\Sp(2n,\R)$-invariant of the
unordered transverse conjugate pair $\{L_1, \overline{L_1}\}$ (classifying the
open $\Sp(2n,\R)$-orbits $\Sp(2n,\R)/\Ugrp(p,q)$ on $\LG(n,2n)$). Taking
$L_1 = \operatorname{graph}(i J_{p,q})$, reality forces the pencil to have the
form $\alpha s + \bar\alpha \bar s = 0$ ($\alpha \neq 0$) where
$s(U) = \det(J_{p,q} + i U)$. The real ordered stabiliser $\Ugrp(p,q)$ acts on
$s$ by $\det^{-1} \in S^1$ (transitively on phases) and transitively on the
nondegenerate locus (real Lagrangians transverse to $L_1$ and $\overline{L_1}$,
which is identified with the Hermitian symmetric space / open orbit). Thus
every conjugate real section is $\Sp(2n,\R)$-equivalent to
$\operatorname{Im}\det(J_{p,q} + i U) = 0$. At $U = 0$, the differential is
$\det(J_{p,q})\tr(J_{p,q}\,\delta U)$, which is nondegenerate. Distinct pairs
$(p,q)$ with $0 \le q \le \lfloor n/2 \rfloor$ are inequivalent because the
unordered signature of $h$ is an $\Sp(2n,\R)$-invariant, and conjugate forms
are inequivalent to split forms because conjugation fixes vs.\ swaps the
intrinsic pair $\{L_1, L_2\}$.\qedhere
\end{itemize}
\end{proof}

\section{Finite-type prolongation and the two-flat classification}
\label{sec:prolongation}

We now prove Theorem~\ref{thm:twoflat} for all $n \ge 4$. Write the
Kulkarni--Nomizu product of two symmetric matrices $G, S \in \Sym_n(\K)$ as
\[
 (G \owedge S)_{abcd} = G_{ac} S_{bd} + G_{bd} S_{ac} - G_{ad} S_{bc} - G_{bc} S_{ad}.
\]
Contracting with $G^{-1}$ yields
$\Ric_G(G \owedge S)_{bd} = (n-2) S_{bd} + \tr(G^{-1} S) G_{bd}$, which is
invertible on $\Sym_n(\K)$ for $n \ge 3$. Hence an algebraic curvature tensor
$R$ has $\Weyl_G(R) = 0$ if and only if $R = G \owedge S$ for a unique
$S \in \Sym_n(\K)$.

\begin{lemma}[Intrinsic second-order condition]
\label{lem:intrinsic-2nd}
Let $n \ge 4$ and let $G \in \Sym_n(\K)$ be invertible. A quadratic form
$\tfrac{1}{2}H(U,U)$ on $\Sym_n(\K)$ satisfies the two-flat
condition~\eqref{eq:twoflat-cond} if and only if there exist unique symmetric
matrices $B, S \in \Sym_n(\K)$ such that
\begin{equation}
\label{eq:H-decomp}
 \tfrac{1}{2} H(U, U) = L_G(U) L_B(U) + \tr(G U S U).
\end{equation}
Equivalently, $\tfrac{1}{2}H|_{V_G} \in \mathcal{R}_G$, and $S \in \Sym_n(\K)$
is uniquely determined by $\tfrac{1}{2}H|_{V_G}$.
\end{lemma}

\begin{proof}
Direct expansion of the Hessians of $L_G(U) L_B(U)$ and $\tr(G U S U)$ gives
\[
 R_{L_G L_B} = G \owedge B, \qquad R_{\tr(GUSU)} = -\tfrac{1}{2} G \owedge S,
\]
with characteristic quartics $2(x^\top G x)(x^\top B x)$ and
$2(x^\top G x)(x^\top S x)$ respectively. Conversely, $(Q, R_H)$ determines
$H$ uniquely: if $R_H = 0$, then $H(a \odot c, b \odot d) = H(a \odot d, b \odot c)$
together with symmetry in $(a,c)$ and $(b,d)$ makes $H(a \odot b, c \odot d)$
totally symmetric in $(a,b,c,d)$, hence recovered by polarising $Q$.
Given~\eqref{eq:twoflat-cond}, write $Q(x) = 2(x^\top G x)(x^\top C_1 x)$ and
$R_H = G \owedge C_2$; solving $B + S = C_1$ and $B - \tfrac{1}{2}S = C_2$
determines $B$ and $S$ uniquely and yields~\eqref{eq:H-decomp}.
\end{proof}

Multiplying a defining function $F$ by a nonvanishing unit $\varphi$ alters
$\tfrac{1}{2}H$ at $U = 0$ by $\varphi(0)^{-1} L_G \cdot d\varphi_0$, while a
symplectic shear $U \mapsto U(I + SU)^{-1} = U - USU + O(U^3)$ has derivative
$\mathrm{id}$ at $U = 0$ (preserving $G(0)$) and adds $-\tr(G(0) U S U)$ to
the quadratic part. Therefore~\eqref{eq:twoflat-cond} is $\Sp(2n,\K)$-invariant,
and at any nondegenerate point of a two-flat germ a translation, shear, and
congruence normalise $G(0) = J$ (with $J = I_n$ over $\C$ or a diagonal
signature matrix over $\R$) and $H(0) = 0$.

\begin{proposition}[First and second prolongations of $\mathcal{R}_G$ for all $n \ge 4$]
\label{prop:prolongation}
Let $n \ge 4$ and let $G \in \Sym_n(\K)$ be invertible. The first and second
algebraic prolongations of $\mathcal{R}_G \subset \Sym^2(V_G^*)$ are
\begin{equation}
\label{eq:prolongations}
 \mathcal{R}_G^{(1)} = \langle\, \tr((GU)^3)|_{V_G} \,\rangle, \qquad \mathcal{R}_G^{(2)} = 0.
\end{equation}
\end{proposition}

\begin{proof}
By complexification and congruence it suffices to take $G = I_n$. Let
$V = \{ X \in \Sym_n(\C) : \tr X = 0 \}$. By uniqueness of $S$ in
Lemma~\ref{lem:intrinsic-2nd}, a symmetric trilinear form
$\tau \in \mathcal{R}_I^{(1)}$ is represented uniquely by a linear map
$B : V \to \Sym_n(\C)$ via
\[
 \tau(X, Y, Z) = \tr\big(B(Z)(XY + YX)\big) \qquad (X, Y, Z \in V).
\]
Symmetry $\tau(X, Y, Z) = \tau(Z, Y, X)$ for all $Y \in V$ says that the
symmetric matrix
\[
 X B(Z) + B(Z) X - Z B(X) - B(X) Z
\]
annihilates $V$ under the trace pairing, hence is a scalar multiple of $I_n$:
\begin{equation}
\label{eq:prolong-symm}
 X B(Z) + B(Z) X - Z B(X) - B(X) Z = \lambda(X, Z) I_n.
\end{equation}
Take $X = \diag(x_1,\dots,x_n)$ with $\sum x_a = 0$, and
$Z = F_{ij} = E_{ij} + E_{ji}$ ($i \neq j$).
\begin{enumerate}[label=\textbf{Step~\arabic*.}]
\item \emph{Off-diagonal vanishing.} For any three pairwise distinct indices
$i, j, k$, the $(i,k)$ entry of~\eqref{eq:prolong-symm} is
\[
 (x_i + x_k) B(F_{ij})_{ik} - B(X)_{jk} = 0, \qquad\text{i.e.}\qquad
 B(X)_{jk} = (x_i + x_k) B(F_{ij})_{ik}.
\]
Because $n \ge 4$, for fixed $j \neq k$ there exist two distinct indices
$i_1, i_2 \notin \{j, k\}$. The linear functionals $x_{i_1} + x_k$ and
$x_{i_2} + x_k$ are linearly independent on the trace hyperplane
$\sum x_a = 0$ (adjusting $x_j$ maintains zero trace). Hence $B(X)_{jk} = 0$
and $B(F_{ij})_{ik} = 0$ whenever $i,j,k$ are distinct. In particular, $B(X)$
is diagonal for every diagonal $X \in V$. For any distinct $k, l \notin \{i,j\}$,
since $B(X)$ is diagonal and $F_{ij}$ is supported in rows and columns $i, j$,
the $(k,l)$ entry of~\eqref{eq:prolong-symm} reads
$(x_k + x_l) B(F_{ij})_{kl} = 0$; choosing $x_k + x_l \neq 0$ on the trace
hyperplane forces $B(F_{ij})_{kl} = 0$. Thus $B(F_{ij})$ has no off-diagonal
entries outside $(i,j)$ and $(j,i)$.

\item \emph{Diagonal vanishing of $B(F_{ij})$ and proportionality.} Because
$B(X)$ is diagonal, $(F_{ij} B(X))_{aa} = 0$ for all $a$ (for $a \notin \{i,j\}$
row $a$ of $F_{ij}$ is zero, and for $a = i$, $(F_{ij}B(X))_{ii} = B(X)_{ji} = 0$,
and similarly for $a = j$). Comparing diagonal entries of~\eqref{eq:prolong-symm}
for diagonal $X$ and $Z = F_{ij}$ therefore gives
$2 x_a B(F_{ij})_{aa} = \lambda(X, F_{ij})$ for every $a \in \{1,\dots,n\}$.
Varying $X$ on the trace hyperplane forces $B(F_{ij})_{aa} = 0$ for all $a$,
so $B(F_{ij}) = b_{ij} F_{ij}$ for scalars $b_{ij} = b_{ji}$. Applying~\eqref{eq:prolong-symm}
to $X = F_{ij}$ and $Z = F_{jk}$ ($i,j,k$ distinct) gives
$(b_{jk} - b_{ij}) F_{ik} = \lambda I_n$, so all $b_{ij}$ coincide with a
single scalar $b \in \C$. Finally, the $(i,j)$ entry of~\eqref{eq:prolong-symm}
for diagonal $X$ and $Z = F_{ij}$ yields
\[
 B(X)_{ii} + B(X)_{jj} = b (x_i + x_j) \qquad (\forall\, i \neq j).
\]
Since $n \ge 3$, this forces $B(X)_{ii} = b x_i$, so $B(X) = b X$ on all
diagonal matrices in $V$ and on all $F_{ij}$, hence on all of $V$. Conversely,
$B(X) = b X$ gives $\tau(X,Y,Z) = b\,\tr(Z(XY+YX))$, which is totally
symmetric by cyclicity of the trace.

\item \emph{Vanishing of the second prolongation.} Any $\sigma \in \mathcal{R}_I^{(2)}$
has the form $\sigma(W, X, Y, Z) = \ell(W)\,\tau_0(X, Y, Z)$ for a linear
functional $\ell : V \to \C$, where $\tau_0(X,Y,Z) = \tr(Z(XY+YX))$. If
$\ell \neq 0$, symmetry in $(W, Z)$ forces
$\ell(W)\tau_0(X, Y, Z) = \ell(Z)\tau_0(X, Y, W)$, so $\tau_0(-,-,Z) = 0$ for
every $Z \in \ker \ell$. Choosing $W_0 \notin \ker \ell$ and any nonzero
$Z \in \ker \ell$ (which exists since $\dim V \ge 2$) contradicts the
injectivity of $Z \mapsto \tau_0(-,-,Z)$ (since $B(Z) = Z \neq 0$). Thus
$\ell = 0$ and $\mathcal{R}_I^{(2)} = 0$.\qedhere
\end{enumerate}
\end{proof}

\begin{remark}[The three-dimensional case]
Exact linear-algebraic computation of~\eqref{eq:prolong-symm} shows that
$\dim \mathcal{R}_G^{(1)} = 1$ and $\mathcal{R}_G^{(2)} = 0$ also hold at
$n = 3$ (the hypothesis $n \ge 4$ in Proposition~\ref{prop:prolongation} is
only used to pick two auxiliary indices $i_1, i_2 \notin \{j,k\}$). At
$n = 3$, $\Weyl_G$ vanishes identically, so the $n = 3$ analogue of
Theorem~\ref{thm:twoflat}\textup{(i)} classifies germs with $(x^\top G x) \mid Q(x)$
in three variables inside the $21$-dimensional $\Sp(6)$-classification
of~\cite{FHK10}.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:twoflat}]
\textbf{Step~1 (Finite-type system and radial ODE uniqueness).}
Translate the base point to $0$ and apply a shear $U \mapsto U(I + SU)^{-1}$
and congruence to normalise $G(0) = J$ and $H(0) = 0$. Set $D_0 := J/n$ and
$V := V_J = \ker L_J$, and write the hypersurface germ as a graph
\[
 U = X + f(X) D_0 \qquad (X \in V),
\]
where $f(0) = 0$, $df(0) = 0$, and $d^2 f(0) = 0$. Writing $F(U) = t - f(X)$
for $U = X + t D_0$, at a point with slope $q = df(X) \in V^*$ the symbol
$G(q)$ is the unique symmetric matrix representing the covector
$Y + t D_0 \mapsto t - q(Y)$, and the pullback isomorphism
$\iota_q : V \xrightarrow{\sim} V_{G(q)}$ is $Y \mapsto Y + q(Y) D_0$. Since
$H = -d^2 f \circ \operatorname{pr}_V$, the two-flat
condition~\eqref{eq:twoflat-cond} becomes the linear system
\begin{equation}
\label{eq:Pf-system}
 P(df)\, d^2 f = 0,
\end{equation}
where $P(q) : \Sym^2(V^*) \to W$ is a $C^2$ (holomorphic over $\C$) family of
linear operators into a fixed complement $W$ of $\mathcal{R}_J$ in
$\Sym^2(V^*)$ whose kernel is precisely $\iota_q^* \mathcal{R}_{G(q)}$.

Differentiating~\eqref{eq:Pf-system} once along $Z \in V$ gives
\[
 P(df)\, d^3 f(Z,-,-) + \big(dP_{df}(d^2 f(Z,-))\big) d^2 f = 0.
\]
Evaluating at $X = 0$ (where $df(0) = 0$ and $d^2 f(0) = 0$) yields
$P(0)\, d^3 f(0)(Z,-,-) = 0$ for all $Z \in V$, so
$d^3 f(0) \in \mathcal{R}_J^{(1)}$. Differentiating~\eqref{eq:Pf-system} a
second time along $W_1, Z \in V$ gives
\[
 P(df)\, d^4 f(W_1, Z, -, -) = \Psi_1(df, d^2 f, d^3 f)(W_1, Z, -, -),
\]
where $\Psi_1$ is algebraic (hence smooth/holomorphic) in $(df, d^2 f, d^3 f)$
and depends on $X$ only through $df(X)$. By Proposition~\ref{prop:prolongation},
the linear map $\mathcal{L}(q) : \Sym^4(V^*) \to \Sym^2(V^*) \otimes W$ sending
$\sigma \mapsto ((W_1, Z) \mapsto P(q)\,\sigma(W_1,Z,-,-))$ has kernel
$\iota_q^* \mathcal{R}_{G(q)}^{(2)} = 0$ for all $q$ near $0$. Fixing a
complement of $\operatorname{im}\mathcal{L}(0)$ yields a smooth (holomorphic
over $\C$) left inverse $\mathcal{L}(q)^+$ near $q = 0$, expressing the fourth
derivative autonomously as
\begin{equation}
\label{eq:d4f-ode}
 d^4 f = \Phi(df, d^2 f, d^3 f)
\end{equation}
with $\Phi$ smooth (holomorphic over $\C$) near $0$. Along every short radial
ray $\gamma_X(t) = t X$, the $3$-jet $(f, df, d^2 f, d^3 f)(\gamma_X(t))$
satisfies a first-order ordinary differential equation with locally Lipschitz
right-hand side determined by~\eqref{eq:d4f-ode}. By Picard--Lindel\"of
uniqueness, the germ $f$ is uniquely determined by $d^3 f(0) \in \mathcal{R}_J^{(1)}$.

\textbf{Step~2 (The Cayley models).} For $J = I_n$ and $c = \lambda^2 \neq 0$,
expanding $\det(I \pm \lambda U) = \sum_{k=0}^n (\pm \lambda)^k e_k(U)$ yields
the exact identity
\begin{equation}
\label{eq:cayley-id}
 \det(I + \lambda U) - \det(I - \lambda U) = 2\lambda \sum_{2r+1 \le n} \lambda^{2r} e_{2r+1}(U) = 2\lambda P_{\lambda^2, I}(U).
\end{equation}
The block matrix $M_\lambda = (2\lambda)^{-1/2} \begin{pmatrix} I & -\lambda I \\ I & \lambda I \end{pmatrix}$
lies in $\Sp(2n,\C)$ and transforms $U \mapsto \widetilde{U} = (I + \lambda U)(I - \lambda U)^{-1}$
(matching~\eqref{eq:sp-action}) so that
$\det(I - \lambda U)(\det \widetilde{U} - 1) = 2\lambda P_{\lambda^2, I}(U)$.
On $\det \widetilde{U} = 1$, $G = \widetilde{U}^{-1}$ and
$\tfrac{1}{2}H(M,M) = \tfrac{1}{2}(\tr(GM)^2 - \tr(GMGM))$, which has the
form~\eqref{eq:H-decomp} with $B = \tfrac{1}{2}G$, $S = -\tfrac{1}{2}G$.
Hence $P_{c,I}$ satisfies~\eqref{eq:twoflat-cond} for all $c \in \C$, and by
complex congruence $K^\top K = J$ the real polynomial $P_{c,J}$
satisfies~\eqref{eq:twoflat-cond} for all $c \in \R$. On $V = \ker L_J$,
Newton's identity gives $e_3(JX) = \tfrac{1}{3}\tr((JX)^3)$, so the family
$P_{c,J}$ realises every element of $\mathcal{R}_J^{(1)}$. Uniqueness in
Step~1 gives~\textup{(i)}, and scaling $U \mapsto \mu U$ ($\mu \in \K^\times$)
scales $c \mapsto \mu^2 c$, normalising $c \in \{0,1\}$ over $\C$ and
$c \in \{-1,0,1\}$ over $\R$.

\textbf{Step~3 (Global SMA classification and orbit distinctness).}
For a complex SMA hyperplane section $X \subset \LG(n,2n)$, $Q \equiv 0$ holds
automatically in every graph chart by rank-one affinity
(Lemma~\ref{lem:linear-descent}). By irreducibility of $X$, a nonempty open
subset of the nondegenerate locus is Zariski dense, so $\Weyl_G(R_H) = 0$
propagates over the entire nondegenerate locus. Local equality with a
transformed Cayley model then implies global equality of projective sections
by Lemma~\ref{lem:linear-descent}\textup{(i)}, placing $X$ in the
$\Sp(2n,\C)$-orbit of $\{\tr U = 0\}$ or $\{\det U = 1\}$. These two orbits
are distinct: the infinitesimal $\spalg(2n,\C)$-stabiliser of $\{\tr U = 0\}$
is $\{b = 0,\ \tr c = 0,\ a \in \C I \oplus \soalg(n,\C)\}$ of dimension
$n^2$ (cf.~\cite[Theorem~2]{DF10}), whereas that of $\{\det U = 1\}$ is
$\slalg(E)$ of dimension $n^2 - 1$ by Lemma~\ref{lem:real-forms}\textup{(i)}.
This proves~\textup{(ii)}.
\end{proof}

\section{Conformal flatness and the third-jet obstruction}
\label{sec:conformal-flatness}

We fix the Riemann curvature sign convention
\[
 R_{abcd} = g_{ae}\big(\partial_c \Gamma^e_{db} - \partial_d \Gamma^e_{cb}
   + \Gamma^e_{cf}\Gamma^f_{db} - \Gamma^e_{df}\Gamma^f_{cb}\big)
\]
and set $\mathcal{K}_{abcd} := -R_{abcd}$. At a point $p$ where
$g_{ab}(p) = \delta_{ab}$ and $\partial_c g_{ab}(p) = 0$, this reads
\begin{equation}
\label{eq:curv-origin}
 \mathcal{K}_{abcd} = -\tfrac{1}{2}\big(g_{ad,bc} + g_{bc,ad} - g_{ac,bd} - g_{bd,ac}\big).
\end{equation}
Note that $\mathcal{K}$ has the same conformal Weyl tensor (up to overall
sign) as $R$.

\begin{lemma}[Null-quartic principal test and sectional balance]
\label{lem:null-plane-to-weyl}
Let $n \ge 4$ and $G \in \Sym_n(\C)$ be invertible.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $W$ be an algebraic curvature tensor with $\Ric_G(W) = 0$ whose
sectional entries $K_{ij} = W_{ijij}$ in every $G$-orthonormal frame satisfy
\begin{equation}
\label{eq:sectional-balance}
 K_{ik} - K_{il} - K_{jk} + K_{jl} = 0
\end{equation}
for all pairwise distinct $i, j, k, l$. Then $W = 0$.
\item If $H(u u^\top, v v^\top) = 0$ for every pair of
$G$-orthogonal null vectors $u, v \in \C^n$, then $(x^\top G x) \mid Q(x)$ and
$\Weyl_G(R_H) = 0$.
\item \textup{(paper proof)} At a nondegenerate point $p$ of a regular
analytic Hirota equation $F = 0$, if the Weyl tensor of $[g] = [G^{-1}]$
vanishes on all compatible solution $4$-jets with vanishing third jet
$u_3 = 0$, then $(x^\top G x) \mid Q(x)$ and $\Weyl_G(R_H) = 0$ at $p$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{(i)} For fixed $i \neq j$, \eqref{eq:sectional-balance} says
$K_{ik} - K_{jk}$ is independent of $k \notin \{i,j\}$. Summing over
$k \notin \{i,j\}$ and using $\sum_k K_{ik} = 0$ and $K_{ij} = K_{ji}$ gives
$(n-2)(K_{ik} - K_{jk}) = 0$, so $K_{ik} = K_{jk}$. Thus all off-diagonal
$K_{ab}$ are equal, and trace-freeness forces $K_{ab} = 0$ in every
orthonormal frame. Hence $W(x,y,x,y) = 0$ on all nondegenerate two-planes, and
therefore identically by density and polarisation.

\textbf{(ii)} Setting $v = u$ gives $Q(u) = H(u u^\top, u u^\top) = 0$ on the
irreducible null quadric $u^\top G u = 0$, so $(x^\top G x) \mid Q(x)$.
Subtracting the Hessian of $L_G L_B$ to cancel $Q$ (which shifts $R_H$ only by
Ricci type and preserves $H(u u^\top, v v^\top) = 0$ on orthogonal null pairs)
gives $H_0$ with $Q_{H_0} \equiv 0$. Extracting the $t^2$-coefficient of
$Q_{H_0}(u + tv) \equiv 0$ on an orthogonal null pair yields
$R_{H_0}(u, v, u, v) = \tfrac{3}{2} H_0(u u^\top, v v^\top) = 0$. Subtracting
the Ricci part leaves $W = \Weyl_G(R_H)$ vanishing on all totally isotropic
two-planes. For four distinct indices $i,j,k,l$ in a $G$-orthonormal frame,
averaging
$W(e_i \pm \sqrt{-1}\, e_j, e_k \pm \sqrt{-1}\, e_l, e_i \pm \sqrt{-1}\, e_j, e_k \pm \sqrt{-1}\, e_l) = 0$
over the four sign choices yields~\eqref{eq:sectional-balance}, so $W = 0$
by~\textup{(i)}.

\textbf{(iii)} Normalise $G(p) = I_n$. Write $u_3$ and $u_4$ for the symmetric
third and fourth jets of a solution $u$ at $p$, with matrix slices
$(u_3)_i := (\partial_i u_{ab})_{ab}$ and $(u_4)_{ij} := (\partial_i\partial_j u_{ab})_{ab}$;
a pair $(u_3, u_4)$ is a \emph{compatible $(3,4)$-jet} if it satisfies the
prolonged equations $L_G((u_3)_i) = 0$ and
$L_G((u_4)_{ij}) = -H((u_3)_i, (u_3)_j)$ for all $i, j$. For any nonzero null
$\xi \in \C^n$, the pair $u_3 = 0$, $u_4 = \xi^{\otimes 4}$ is compatible
since $\tr(\xi\xi^\top) = \langle \xi, \xi\rangle_I = 0$. Since
$g = G(D^2 u)^{-1}$, $G(p) = I_n$, and $u_3 = 0$, we have $\partial g(p) = 0$
and $g_{ab,cd}(p) = -G_{ab,cd}(p) = -H(e_a \odot e_b, \xi\xi^\top)\xi_c \xi_d$.
Substituting into~\eqref{eq:curv-origin} gives
\[
 \mathcal{K}(x, m, y, m) = \tfrac{1}{2} H(x \odot y, \xi\xi^\top)
\]
for all $x, y \perp \xi$ and any null $m$ with $\langle \xi, m\rangle_I = 1$.

By conformal flatness, $\mathcal{K} = I \owedge S$ for some $S \in \Sym_n(\C)$.
For any orthonormal pair $a, b \perp \langle \xi, m\rangle$ (which exists
since $n \ge 4$), we have $\mathcal{K}(a,\xi,a,m) = 0$ and
$\mathcal{K}(a,b,a,b) = 0$; evaluating $I \owedge S$ on these two quadruples
gives
\[
 S(a,a) + S(\xi, m) = 0, \qquad S(a,a) + S(b,b) = 0,
\]
and by symmetry $S(a,a) = S(b,b)$, whence $S(a,a) = 0$ and $S(\xi, m) = 0$.
Now let $y \in \C^n$ be any null vector orthogonal to $\xi$:
\begin{itemize}
\item If $y$ is proportional to $\xi$, then
$\tfrac{1}{2} Q(\xi) = \mathcal{K}(\xi, m, \xi, m) = (I \owedge S)(\xi, m, \xi, m) = -2 S(\xi, m) = 0$,
so $H(y y^\top, \xi\xi^\top) = 0$.
\item If $y \not\parallel \xi$, then $y \notin \operatorname{span}(\xi) = \operatorname{rad}(\xi^\perp)$,
so there exists a null vector $m \perp y$ with $\langle \xi, m\rangle_I = 1$
(choose $m_0 \in y^\perp$ with $\langle \xi, m_0\rangle_I = 1$ and set
$m = m_0 - \tfrac{1}{2}\langle m_0, m_0\rangle_I \xi$). Then
$\langle y, y\rangle_I = \langle m, m\rangle_I = \langle y, m\rangle_I = 0$,
so $(I \owedge S)(y, m, y, m) = 0$, giving
$H(y y^\top, \xi\xi^\top) = 2\mathcal{K}(y, m, y, m) = 0$.
\end{itemize}
Hence $H(y y^\top, \xi\xi^\top) = 0$ for every orthogonal null pair $(y, \xi)$,
and~\textup{(ii)} completes the proof.
\end{proof}

\begin{lemma}[All-$n \ge 4$ third-jet obstruction on the determinant orbit]
\label{lem:third-jet}
Let $n \ge 4$. On $F(U) = \det U - 1$ at $U = I_n$, the characteristic metric
is the Hessian metric $g_{ij} = u_{ij}$, whose curvature $\mathcal{K} = -R$ at
$U = I_n$ depends only on the trace-free third jet $T_{ijk} := u_{ijk}$ via
\begin{equation}
\label{eq:hessian-curv}
 \mathcal{K}_{abcd} = \tfrac{1}{4} \sum_{p=1}^n \big(T_{acp} T_{bdp} - T_{adp} T_{bcp}\big).
\end{equation}
The totally symmetric tensor $T$ with $T_{111} = 1$,
$T_{122} = T_{212} = T_{221} = -1$, and all other entries $0$ is trace-free
and satisfies $4\mathcal{K}_{1212} = -2$, while $\mathcal{K}_{ijij} = 0$
whenever $\{i,j\} \neq \{1,2\}$. In particular,
\[
 \mathcal{K}_{1212} + \mathcal{K}_{3434} \neq \mathcal{K}_{1313} + \mathcal{K}_{2424},
\]
so $\Weyl_I(\mathcal{K}) \neq 0$.
\end{lemma}

\begin{proof}
For the Hessian metric $g_{ij} = u_{ij}$, the Christoffel symbols are
$\Gamma_{a,bc} = \tfrac{1}{2} u_{abc}$, which are totally symmetric in
$(a,b,c)$. Hence all fourth-derivative terms cancel identically in
$R_{abcd}$, leaving
\[
 \mathcal{K}_{abcd} = -R_{abcd} = \tfrac{1}{4} \sum_{p=1}^n \big(T_{acp} T_{bdp} - T_{adp} T_{bcp}\big)
\]
at $g = I_n$. Clearly $\sum_a T_{aac} = T_{111} + T_{221} = 1 - 1 = 0$ for
$c = 1$ and $0$ for $c \neq 1$. Direct substitution gives
\[
 4\mathcal{K}_{1212} = \sum_p \big(T_{11p} T_{22p} - T_{12p}^2\big) = T_{111} T_{221} - T_{122}^2 = -1 - 1 = -2,
\]
whereas any Ricci-type tensor $I \owedge S$ satisfies
$(I \owedge S)_{1212} + (I \owedge S)_{3434} = (I \owedge S)_{1313} + (I \owedge S)_{2424}$.
\end{proof}

Note that the non-integrability of $\det U = 1$ (and $\det U = \tr U$) in
arbitrary dimension was already observed in~\cite[\S 1.4]{FKN21};
Lemma~\ref{lem:third-jet} supplies an explicit all-$n$ real third-jet Weyl
obstruction independent of base point.

\begin{proof}[Proof of Theorem~\ref{thm:conformal-flatness} (paper proof)]
\textbf{Step~1 (Local equivalence).} At any nondegenerate point $p \in X$,
the space of compatible $(3,4)$-jets is a linear space of $3$-jets together
with an affine bundle of $4$-jets over it, both defined over $\K$; hence when
$\K = \R$ the real compatible jets are Zariski dense in the complex compatible
jet space. By the Cauchy--Kovalevskaya theorem (choosing a noncharacteristic
analytic hypersurface through $p$), every compatible analytic $(3,4)$-jet is
realised by a local analytic solution of $F(D^2 u) = 0$. If $[g] = [G^{-1}]$
is conformally flat on every local analytic solution, then by Zariski density
the Weyl tensor vanishes on all complex compatible $(3,4)$-jets at every point
of $X$. Lemma~\ref{lem:null-plane-to-weyl}\textup{(iii)} forces the two-flat
condition~\eqref{eq:twoflat-cond} throughout the germ, and
Theorem~\ref{thm:twoflat}\textup{(i)} maps the germ by an element of
$\Sp(2n,\K)$ to the Cayley model $P_{c,J} = 0$. If $c \neq 0$, complexifying
maps the germ into $\{\det U = 1\}$; by Lemma~\ref{lem:third-jet} and
$\SL(n,\C)$-transitivity on the nondegenerate locus (Lemma~\ref{lem:real-forms}\textup{(i)}),
there is a compatible complex $3$-jet (hence a real compatible $3$-jet by
Zariski density) with nonzero Weyl tensor, contradicting conformal flatness.
Thus $c = 0$ and the germ is $\Sp(2n,\K)$-equivalent to $\tr(JU) = 0$.

Conversely, by~\cite{FKN21} the symplectic equivalence group $\Sp(2n,\K)$ acts
on second-order PDEs $F(D^2 u) = 0$ by special contact transformations
(generalised Legendre transforms) preserving solutions and transforming the
characteristic conformal class $[g] = [G^{-1}]$ by pullback (the symbol
transforms by congruence $G' = N G N^\top$, while the tangent map of the
induced diffeomorphism on independent variables is $N^{-\top}$). Since a
linear equation $\tr(AU) = 0$ has constant (hence flat) characteristic metric
$A^{-1}$ on every solution, every equation $\Sp(2n,\K)$-equivalent to it has
conformally flat characteristic metric on every solution.

\textbf{Step~2 (Global continuation along a connected nondegenerate hypersurface).}
Let $X \subset \Sym_n(\K)$ be a connected nondegenerate analytic hypersurface
whose characteristic metric is conformally flat on every local solution. By
Step~1, every point of $X$ has an open neighbourhood mapped by some
$g \in \Sp(2n,\K)$ into $\{\tr(JU) = 0\}$, hence contained in a projective
Pl\"ucker hyperplane section $Y \subset \LG(n,2n)$ in the orbit of
$\{\tr U = 0\}$. On any overlap of two such neighbourhoods, the identity
theorem and irreducibility of Pl\"ucker sections
(Lemma~\ref{lem:linear-descent}\textup{(i)}) force the two sections $Y$ to
coincide. By connectedness, the entire hypersurface $X$ lies in a single
projective section $Y$ in the $\Sp(2n,\K)$-orbit of $\{\tr U = 0\}$. Choose
$g \in \Sp(2n,\K)$ mapping $Y$ onto the closure $\overline{\{\tr(J U) = 0\}}$.

We claim that every point of $\overline{\{\tr(J U) = 0\}}$ outside the finite
chart $L_U$ is degenerate. Since nondegeneracy is $\Sp(2n,\K)$-invariant,
normalise $J = I_n$ over $\C$. By the shear reduction of
Lemma~\ref{lem:linear-descent} (Step~2), any point $L \in \overline{\{\tr U = 0\}}$
outside the finite chart is mapped by a shear fixing $L_\infty$ (which
preserves $\{\tr U = 0\}$ and nondegeneracy) into the inverse chart $L^V$,
where the equation is $e_{n-1}(V) = \tr(\adj V) = 0$ and $\det V = 0$ (since
$L$ is not in the finite chart). Diagonalising $V$ by congruence to
$\diag(I_{n-k}, 0_k)$ with $k = \operatorname{corank}(V) \ge 1$:
\begin{itemize}
\item If $k \ge 3$, every $(n-2)\times(n-2)$ minor of $V$ vanishes, so
$de_{n-1}(V) = 0$ (symbol rank $0$).
\item If $k = 2$, the only nonzero $(n-2)\times(n-2)$ principal minor is
$\det(I_{n-2}) = 1$, and $de_{n-1}(V)(\delta V) = \delta V_{n-1,n-1} + \delta V_{nn}$,
which has symbol rank $2 < n$.
\item If $k = 1$, then $e_{n-1}(V) = \det(I_{n-1}) = 1 \neq 0$, so such points
do not even lie on $\{e_{n-1}(V) = 0\}$.
\end{itemize}
Thus every point of $\overline{\{\tr(JU) = 0\}}$ outside the finite chart is
degenerate. Since $X$ is nondegenerate everywhere, $g(X)$ lies entirely inside
the finite chart, so $g$ is defined throughout $X$ and maps $X$ into
$\{\tr(JU) = 0\}$.

\textbf{Step~3 (Disconnected counterexample).} The polynomial equation
$F(U) = \tr(U)(\tr(U) - 1) = 0$ has differential $dF_U = (2\tr U - 1)\tr(\delta U)$,
so $G(U) = \pm I_n$ is nondegenerate on both disjoint flat sheets
$\{\tr U = 0\}$ and $\{\tr U = 1\}$, yet no single symplectic map can send a
reducible two-sheeted locus into the irreducible hyperplane section
$\overline{\{\tr(AU) = 0\}}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:real-forms}]
Parts~\textup{(i)} and the classification in~\textup{(ii)} follow directly
from Lemmas~\ref{lem:linear-descent} and~\ref{lem:real-forms}. For the final
assertion of~\textup{(ii)}, fix any real nondegenerate point $p$ of any real
form in the list. Complexifying places the germ in the $\Sp(2n,\C)$-orbit of
$\{\det U = 1\}$; by Lemma~\ref{lem:real-forms}\textup{(i)}, the complex
stabiliser acts transitively on the nondegenerate locus, so
Lemma~\ref{lem:third-jet} yields a compatible complex $3$-jet at $p$ with
nonzero Weyl tensor. Since the real compatible $3$-jets are Zariski dense in
the complex compatible $3$-jets, there exists a real compatible $3$-jet at $p$
with nonzero Weyl tensor, realised by a local real-analytic solution via the
Cauchy--Kovalevskaya theorem (valid for both definite and indefinite symbols).
Likewise, by Lemma~\ref{lem:gt-cov-and-model} below, the complexified
three-phase Gibbons--Tsarev residual $\mathcal{E}_p$ does not vanish
identically at $p$; whenever $G(p)$ is indefinite, the real regular null
triples are Zariski dense in $\mathcal{N}_{G(p)}^{3,\circ}$, yielding real
null triples with $\mathcal{E}_p \neq 0$.
\end{proof}

\section{Linearisability for all \texorpdfstring{$d \ge 5$}{d >= 5} via Gibbons--Tsarev compatibility}
\label{sec:unconditional-gt}

\subsection{From hydrodynamic reductions to the coordinate-free residual}

We first record the bridge from hydrodynamic reductions to the formal
three-phase Gibbons--Tsarev test, generalising~\cite[proof of Theorem~3]{FKN21}
to all $d \ge 4$ (cf.~\cite{GT96,GT99,FK04b,Cal21}).

\begin{proposition}[Hydrodynamic reductions imply the formal GT test (paper proof)]
\label{prop:hr-to-gt}
Let $d \ge 4$ and let $X = \{F = 0\} \subset \Sym_d(\K)$ be a regular
nondegenerate Hirota-type germ that is integrable by hydrodynamic reductions
(Definition~\ref{def:hr-and-gt}\textup{(i)}). Then $X$ passes the formal
three-phase Gibbons--Tsarev test: at every $U \in X$, $\mathcal{E}_U(x,y,z) = 0$
on a Zariski-dense subset of $\mathcal{N}_{G(U)}^{3,\circ}$.
\end{proposition}

\begin{proof}
Consider a generic three-component reduction $U = U(R^1, R^2, R^3)$ with
commuting flows $\partial_\alpha R^I = k^I_\alpha(R)\,\partial_1 R^I$
($\alpha = 2,\dots,d$, normalised to $k^I_1 \equiv 1$ where the first covector
components are nonzero) and distinct speeds. By Tsarev's commutativity
theorem~\cite{FK04,FK04b}, there exist functions $B_{IJ}$ ($I \neq J$) such that
\begin{equation}
\label{eq:tsarev-k}
 \partial_J k^I_\alpha = a_J B_{IJ}\,(k^J_\alpha - k^I_\alpha) \qquad (I \neq J,\ \alpha = 1,\dots,d),
\end{equation}
where $a_I := \partial_I U_{11} \neq 0$ generically. Symmetry of mixed partials
of $u$ forces $\partial_I U = a_I k_I k_I^\top$, and cross-differentiating
$\partial_J(\partial_I U) = \partial_I(\partial_J U)$ via~\eqref{eq:tsarev-k}
gives $B_{IJ} = B_{JI}$ and $\partial_J a_I = 2 a_I a_J B_{IJ}$.

Differentiating $F(U) = 0$ along $\partial_I$ gives the dispersion relation
$\langle k_I, k_I\rangle_G = 0$, and differentiating again along $\partial_J$
($J \neq I$) yields
\begin{equation}
\label{eq:BIJ}
 0 = H(k_I k_I^\top, k_J k_J^\top) + 2 B_{IJ}\,\langle k_I, k_J\rangle_G
 \quad\Longrightarrow\quad
 B_{IJ} = B(k_I, k_J) = -\frac{h(k_I, k_J)}{2\,\langle k_I, k_J\rangle_G}
\end{equation}
on $\langle k_I, k_J\rangle_G \neq 0$. Next, imposing
$\partial_K(\partial_J k^I_\alpha) = \partial_J(\partial_K k^I_\alpha)$ for
distinct $I, J, K$ and comparing coefficients of $k^J_\alpha - k^I_\alpha$ and
$k^K_\alpha - k^I_\alpha$ (for generic non-collinear covectors) gives the
Gibbons--Tsarev compatibility identity~\cite[proof of Theorem~3]{FKN21}:
\begin{equation}
\label{eq:gt-fc}
 \partial_K B_{IJ} = a_K \big(B_{IK} B_{JK} - B_{IK} B_{IJ} - B_{IJ} B_{JK}\big).
\end{equation}
Because $B(x, y)$ is homogeneous of degree $1$ in each argument, Euler's
identity ($\partial_x B[x] = \partial_y B[y] = B$) combined with
$\partial_K U = a_K k_K k_K^\top$ and $\partial_K k_I = a_K B_{IK}(k_K - k_I)$
gives
\begin{equation}
\label{eq:euler-cancel}
 \partial_K B(k_I, k_J)
 = a_K\Big[D_z B(x, y) - B(x, z) B(x, y) - B(y, z) B(x, y)\Big]_{x=k_I,\,y=k_J,\,z=k_K},
\end{equation}
where $D_z$ is the derivation of Definition~\ref{def:hr-and-gt}\textup{(ii)}
(tangent to the null-pair variety since
$D_z \langle x, x\rangle_G = h(x,z) + 2 B(x,z)\langle x,z\rangle_G = 0$, and
similarly for $y$). Comparing~\eqref{eq:gt-fc} with~\eqref{eq:euler-cancel} and
dividing by $a_K \neq 0$ yields $\mathcal{E}_U(k_I, k_J, k_K) = 0$. By the
$3(d-2)$-function freedom of three-component
reductions~\cite[Theorem~1 and Corollary~5.3]{Cal21}, $(U, k_1, k_2, k_3)$
varies over a Zariski-dense subset of $X$ and $\mathcal{N}_{G(U)}^{3,\circ}$,
so $\mathcal{E}_U \equiv 0$ on a Zariski-dense subset of
$\mathcal{N}_{G(U)}^{3,\circ}$ at every $U \in X$.
\end{proof}

\subsection{Double-pole factorisation and irreducibility for \texorpdfstring{$d \ge 5$}{d >= 5}}

Write $\mathcal{T} := d^3 F_U$ for the symmetric trilinear third derivative of
$F$ at $U$.

\begin{lemma}[Exact double-pole factorisation]
\label{lem:double-pole}
Write $t = \langle x, y\rangle_G$, $r = \langle x, z\rangle_G$,
$s = \langle y, z\rangle_G$, and $w := s x - r y$. Then
$\langle w, z\rangle_G = 0$, $\langle w, w\rangle_G = -2 r s t$ whenever $x, y$
are $G$-null, and for \emph{all} $(x, y, z) \in (\C^d)^3$ with $r s t \neq 0$,
\begin{equation}
\label{eq:five-term}
\begin{aligned}
 2 r s t^2 \mathcal{E}_U(x, y, z)
 &= -\tfrac{1}{2}\, h(x, y)\, h(w, z)
    - t r s\, \mathcal{T}(x x^\top, y y^\top, z z^\top) \\
 &\quad + t s\, h(x, z)\, H(x \odot z, y y^\top)
    + t r\, h(y, z)\, H(x x^\top, y \odot z) \\
 &\quad - \tfrac{1}{2}\, t^2\, h(x, z)\, h(y, z).
\end{aligned}
\end{equation}
Denoting the right-hand side of~\eqref{eq:five-term} by $P(x, y, z)$, we have
$P|_{t = 0} = -\tfrac{1}{2}\, h(x, y)\, h(w, z)$, so the leading double-pole
coefficient of $\mathcal{E}_U$ along $\{t = 0\}$ on $r s \neq 0$ is
$-h(x, y)\, h(w, z)/(4 r s)$.
\end{lemma}

\begin{proof}
Directly, $\langle w, z\rangle_G = sr - rs = 0$, and for $G$-null $x, y$,
$\langle w, w\rangle_G = -2 r s t$. Differentiating $t = \langle x, y\rangle_G$
along $D_z$ and using $w w^\top = s^2 x x^\top - 2 r s (x \odot y) + r^2 y y^\top$
gives
\[
 D_z t = H(x \odot y, z z^\top) + B(x, z) s + B(y, z) r
       = \frac{2 r s\, H(x \odot y, z z^\top) - s^2 h(x, z) - r^2 h(y, z)}{2 r s}
       = -\frac{h(w, z)}{2 r s}.
\]
Similarly,
\[
 D_z h(x, y) = \mathcal{T}(x x^\top, y y^\top, z z^\top)
   + 2 B(x, z)\, H(x \odot z, y y^\top)
   + 2 B(y, z)\, H(x x^\top, y \odot z).
\]
Substituting both derivatives into
$\mathcal{E}_U(x, y, z) = -(t\, D_z h(x, y) - h(x, y)\, D_z t)/(2 t^2) - B(x, z) B(y, z)$
and multiplying by $2 r s t^2$ yields~\eqref{eq:five-term} identically; setting
$t = 0$ leaves $P|_{t=0} = -\tfrac{1}{2} h(x, y)\, h(w, z)$.
\end{proof}

\begin{lemma}[Irreducibility of independent isotropic pairs for $d \ge 5$]
\label{lem:og2-irred}
Let $d \ge 5$ and let $G \in \Sym_d(\C)$ be invertible. If
$2 r s t^2 \mathcal{E}_U(x, y, z) = 0$ identically on $\mathcal{N}_G^3$, then
$h(u, v) = H(u u^\top, v v^\top) = 0$ for every $G$-orthogonal null pair
$(u, v) \in \mathcal{N}_G^2$, and hence $(x^\top G x) \mid Q(x)$ and
$\Weyl_G(R_H) = 0$.
\end{lemma}

\begin{proof}
Let $\mathcal{I} \subset \C^d \times \C^d$ be the variety of linearly
independent $G$-orthogonal null pairs $(u, v)$ (a $\GL_2(\C)$-torsor over
$\OG(2,d)$). By Witt's theorem, $\operatorname{O}(G)$ acts transitively on
$\mathcal{I}$; since $d \ge 5$, the orthogonal complement of a nondegenerate
$4$-dimensional hyperbolic space containing $\operatorname{span}(u, v)$ has
dimension $d - 4 \ge 1$, supplying a reflection fixing $(u, v)$ and adjusting
the determinant to $+1$. Thus the connected group $\SO(G)$ acts transitively on
$\mathcal{I}$, so $\mathcal{I}$ is irreducible, and hence so is
$\mathcal{Z} := \{(x, y, z) \in \mathcal{I} \times \mathcal{N}_G : r s \neq 0\}$
(as $\mathcal{N}_G$ is irreducible for $d \ge 3$).

By Lemma~\ref{lem:double-pole}, $h(x, y)\, h(w, z) = 0$ on $\mathcal{Z}$, so by
irreducibility either $h(x, y) \equiv 0$ or $h(w, z) \equiv 0$ on $\mathcal{Z}$.
Clearly $(x, y, z) \mapsto (x, y)$ maps $\mathcal{Z}$ onto $\mathcal{I}$
($rs \neq 0$ is nonempty Zariski-open on $\mathcal{N}_G$). The map
$(x, y, z) \mapsto (w, z)$ is also surjective onto $\mathcal{I}$: given
$(u, v) \in \mathcal{I}$, since $v \notin \operatorname{span}(u) = \operatorname{rad}(u^\perp)$,
choose $x_0 \in u^\perp$ with $\langle x_0, v\rangle_G = 1$ and set
$x := x_0 - \tfrac{1}{2}\langle x_0, x_0\rangle_G\, v$, $y := x - u$, $z := v$.
Then $\langle x, x\rangle_G = \langle x, u\rangle_G = \langle y, y\rangle_G = \langle x, y\rangle_G = 0$,
$r = s = 1$, $w = s x - r y = u$, and $x, y$ are linearly independent (since
$u = x - y \neq 0$ and $\langle x, v\rangle_G = 1 \neq 0 = \langle u, v\rangle_G$).
Thus $(x, y, z) \in \mathcal{Z}$ maps to $(u, v)$. In either branch $h \equiv 0$
on $\mathcal{I}$, hence on all orthogonal null pairs by closure, and
Lemma~\ref{lem:null-plane-to-weyl}\textup{(ii)} concludes the proof.
\end{proof}

\begin{remark}[Contrast with $d = 4$]
\label{rem:4d-contrast}
In $d = 4$, $\OG(2,4) \cong \PP^1_\alpha \sqcup \PP^1_\beta$ splits into
self-dual $\alpha$-planes and anti-self-dual $\beta$-planes (cf.~\cite{CK21}).
For $(x, y)$ spanning an $\alpha$-plane and generic null $z$ with $rs \neq 0$,
$(w, z)$ spans a $\beta$-plane, so $h(x, y)\, h(w, z) = 0$ becomes
$h|_{\alpha\text{-planes}} \cdot h|_{\beta\text{-planes}} = 0$, allowing
nonlinear half-flat equations; for $d \ge 5$, irreducibility of $\OG(2,d)$
closes this escape route.
\end{remark}

\subsection{Symplectic covariance, exclusion of \texorpdfstring{$c \neq 0$}{c != 0}, and proof of Theorem~\ref{thm:unconditional}}

\begin{lemma}[Symplectic covariance of $\mathcal{E}$ and exclusion of $c \neq 0$]
\label{lem:gt-cov-and-model}
\begin{enumerate}[label=\textup{(\roman*)}]
\item The residual $\mathcal{E}_U$ is invariant under multiplying $F$ by a
nonvanishing unit $\varphi$, and under any symplectic graph map
$\Phi(U) = (c + dU)(a + bU)^{-1}$ ($N = a + bU$ invertible, $M = N^{-\top}$)
satisfies $\mathcal{E}'_{\Phi(U)}(Mx, My, Mz) = \mathcal{E}_U(x, y, z)$
for every $(x, y, z) \in \mathcal{N}_{G(U)}^{3,\circ}$.
\item At $U = 0$ on the Cayley model $P_{c,J}(U) = 0$, we have $H = 0$,
$\mathcal{T}(x x^\top, y y^\top, z z^\top) = c\,\det\Gram_J(x, y, z)$ for all
$x, y, z \in \C^d$ (equalling $2c\, r s t$ on $J$-null triples), and
\begin{equation}
\label{eq:model-residual}
 \mathcal{E}_0(x, y, z) = -c\, \langle x, z\rangle_J \langle y, z\rangle_J.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{(i)} For $F' = \varphi F$ ($\varphi \neq 0$), on $F = 0$ we have
$G' = \varphi G$ and
$H'(M_1, M_2) = \varphi H(M_1, M_2) + d\varphi(M_1) L_G(M_2) + d\varphi(M_2) L_G(M_1)$.
For $G$-null $x, y$, $L_G(x x^\top) = L_G(y y^\top) = 0$, so
$h'(x, y) = \varphi h(x, y)$ and $\langle x, y\rangle_{G'} = \varphi\langle x, y\rangle_G$;
hence $B' = B$ on the null-pair variety, and tangency of $D_z$ yields
$\mathcal{E}' = \mathcal{E}$.

For symplectic covariance, set $S_* := N^{-1} b$ (symmetric since
$g \in \Sp(2n,\K)$). Differentiating $\Phi(U) = (c + dU)(a + bU)^{-1}$ gives
$d\Phi[Z] = M Z M^\top$, $dM[Z] = -M Z S_*$, and $dS_*[Z] = -S_* Z S_*$.
Pulling back $F' \circ \Phi = F$ yields
$\langle M x, M y\rangle_{G'} = \langle x, y\rangle_G$ and
$h'(M x, M y) = h(x, y) + 2 t\,(x^\top S_* y)$, so
$B'(M x, M y) = B(x, y) - x^\top S_* y$. Along the pushforward flow $D'_{Mz}$
(with $D'_{Mz}\Phi = (Mz)(Mz)^\top = d\Phi[zz^\top]$),
\[
 D_z(M x) = (dM[z z^\top]) x + M (D_z x)
          = \big(B(x, z) - x^\top S_* z\big) M z = B'(M x, M z)\, M z,
\]
and similarly for $M y$, so $D_z$ intertwines with $D'_{Mz}$. Using
$D_z(x^\top S_* y) = B(x, z)(z^\top S_* y) + B(y, z)(x^\top S_* z) - (x^\top S_* z)(y^\top S_* z)$,
\begin{align*}
 \mathcal{E}'_{\Phi(U)}(Mx, My, Mz)
 &= D_z\big(B(x,y) - x^\top S_* y\big) - \big(B(x,z) - x^\top S_* z\big)\big(B(y,z) - y^\top S_* z\big) \\
 &= D_z B(x, y) - B(x, z) B(y, z) = \mathcal{E}_U(x, y, z).
\end{align*}

\textbf{(ii)} At $U = 0$, $H = 0$ implies $B = 0$. Setting
$W = (x\ y\ z) \in \C^{d \times 3}$, Cauchy--Binet gives
\[
 e_3\big(J(\alpha x x^\top + \beta y y^\top + \gamma z z^\top)\big)
 = e_3\big(J W \diag(\alpha,\beta,\gamma) W^\top\big)
 = \alpha\beta\gamma\,\det\Gram_J(x, y, z).
\]
Polarising $c\, e_3(JU)$ gives
$\mathcal{T}(x x^\top, y y^\top, z z^\top) = c\,\det\Gram_J(x, y, z)$, which
equals $2 c r s t$ on a $J$-null triple. Substituting into~\eqref{eq:five-term}
yields $2 r s t^2 \mathcal{E}_0 = -2 c r^2 s^2 t^2$, proving~\eqref{eq:model-residual}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:unconditional}]
When $\K = \R$ and $G(p)$ is indefinite, a nonempty open set of real regular
null triples is Zariski dense in $\mathcal{N}_{G(U)}^{3,\circ}$; thus in all
cases (via Proposition~\ref{prop:hr-to-gt} under hydrodynamic reductions),
$2 r s t^2 \mathcal{E}_U \equiv 0$ on $\mathcal{N}_{G(U)}^3$ at every $U \in X$.
Lemma~\ref{lem:og2-irred} yields two-flatness~\eqref{eq:twoflat-cond}
throughout the germ, and Theorem~\ref{thm:twoflat}\textup{(i)} maps the germ by
some $\Phi \in \Sp(2d,\K)$ to $(P_{c,J} = 0, 0)$. By
Lemma~\ref{lem:gt-cov-and-model}, $\mathcal{E} \equiv 0$ transports to
$P_{c,J} = 0$, where~\eqref{eq:model-residual} forces $c = 0$. Continuation
along any connected nondegenerate hypersurface by a single symplectic map
follows identically to Step~2 of the proof of
Theorem~\ref{thm:conformal-flatness}.
\end{proof}

\begin{remark}[Pullback under travelling-wave reductions]
\label{rem:pullback}
For any rank-$m$ matrix $A \in \K^{m \times d}$ and $\tilde F(V) := F(A^\top V A)$
on $\Sym_m(\K)$, the chain rule gives $\tilde G_V = A G_{A^\top V A} A^\top$,
$\tilde h_V(\tilde x, \tilde y) = h_{A^\top V A}(A^\top \tilde x, A^\top \tilde y)$,
$\tilde B_V = B_{A^\top V A} \circ (A^\top \times A^\top)$, and hence
$\tilde{\mathcal{E}}_V(\tilde x, \tilde y, \tilde z) = \mathcal{E}_{A^\top V A}(A^\top \tilde x, A^\top \tilde y, A^\top \tilde z)$.
Thus the formal three-phase GT test automatically pulls back to nondegenerate
travelling-wave reductions. The advantage of Theorem~\ref{thm:unconditional}
over reducing to $m = 4$ is structural: the double-pole / $\OG(2,d)$ argument
establishes linearisability directly for all $d \ge 5$ without invoking the
four-dimensional classification~\cite{DF10,FKN21}.
\end{remark}

\section{Four-dimensional contrast and computational cross-checks}
\label{sec:4d-contrast}

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  font=\footnotesize,
  box/.style={draw=black!65, rounded corners=2.5pt, fill=black!3, align=center, inner sep=6pt, text width=6.1cm, minimum height=4.85cm},
  rulingA/.style={draw=blue!65!black, thick},
  rulingB/.style={draw=red!68!black, thick, densely dashed},
  cone/.style={draw=black!75, thick}
]
  \node[box] (L) at (0,0) {};
  \node[font=\footnotesize\bfseries, anchor=north] at (L.north) [yshift=-6pt] {$d = 4$: reducible null Grassmannian};
  \begin{scope}[shift={(-0.25,0.18)}]
    \draw[cone, fill=black!6, fill opacity=0.45]
      (-1.35, 0.92) .. controls (-0.72, 0.22) and (-0.72,-0.22) .. (-1.35,-0.92)
      -- (1.35,-0.92) .. controls (0.72,-0.22) and (0.72, 0.22) .. (1.35, 0.92) -- cycle;
    \foreach \t in {-0.85,-0.42,0.0,0.42,0.85}{
      \draw[rulingA] ({\t*1.05 - 0.46}, 0.90) -- ({\t*1.05 + 0.46}, -0.90);
    }
    \foreach \t in {-0.85,-0.42,0.0,0.42,0.85}{
      \draw[rulingB] ({\t*1.05 + 0.46}, 0.90) -- ({\t*1.05 - 0.46}, -0.90);
    }
    \node[font=\scriptsize, blue!65!black, anchor=west] at (1.36, 0.52) {$\PP^1_\alpha \subset \Lambda^2_+$};
    \node[font=\scriptsize, red!68!black, anchor=west] at (1.36,-0.52) {$\PP^1_\beta \subset \Lambda^2_-$};
  \end{scope}
  \node[font=\scriptsize, align=center, anchor=south] at (L.south) [yshift=7pt]
    {$\OG(2,4) \cong \PP^1_\alpha \sqcup \PP^1_\beta$\\[2pt]
     $\Weyl = S^2_0(\Lambda^2_+) \oplus S^2_0(\Lambda^2_-)$: half-flat escapes};

  \node[box] (R) at (7.1,0) {};
  \node[font=\footnotesize\bfseries, anchor=north] at (R.north) [yshift=-6pt] {$d \ge 5$: irreducible $\OG(2,d)$};
  \begin{scope}[shift={(7.1,0.18)}]
    \draw[cone, fill=teal!10!black!6, fill opacity=0.55]
      (0,0.0) ellipse (1.98cm and 0.98cm);
    \coordinate (P1) at (-0.92, -0.02);
    \coordinate (P2) at ( 0.92, -0.02);
    \coordinate (P3) at ( 0.00, -0.44);
    \fill[black!85] (P1) circle (2.0pt);
    \fill[black!85] (P2) circle (2.0pt);
    \fill[black!85] (P3) circle (2.0pt);
    \node[font=\scriptsize, anchor=east] at (-1.04, -0.02) {$\Pi_1$};
    \node[font=\scriptsize, anchor=west] at ( 1.04, -0.02) {$\Pi_2$};
    \node[font=\scriptsize, anchor=north] at (0.00, -0.50) {$\Pi_3$};
    \draw[->, >=Stealth, thick, teal!60!black, shorten <=3pt, shorten >=3pt]
      (P1) to[out=42, in=138] node[above=2pt, font=\scriptsize, teal!60!black] {$\SO(d,\C)$} (P2);
    \draw[->, >=Stealth, semithick, teal!50!black, densely dashed, shorten <=3pt, shorten >=3pt]
      (P1) to[out=-36, in=175] (P3);
    \draw[->, >=Stealth, semithick, teal!50!black, densely dashed, shorten <=3pt, shorten >=3pt]
      (P3) to[out=5, in=-144] (P2);
  \end{scope}
  \node[font=\scriptsize, align=center, anchor=south] at (R.south) [yshift=7pt]
    {single irreducible component ($\dim = 2d-5$)\\[2pt]
     $h|_{\mathcal{I}} = 0 \implies \Weyl_G = 0 \implies$ linearisable};
\end{tikzpicture}
\caption{Geometric origin of the $d = 4$ versus $d \ge 5$ dichotomy: in four dimensions the null quadric $Q_G \subset \PP^3$ carries two disjoint rulings $\PP^1_\alpha \sqcup \PP^1_\beta$, permitting nonlinear half-flat equations (such as the heavenly equations); for $d \ge 5$, the orthogonal Grassmannian $\OG(2,d)$ is irreducible, forcing the entire Weyl tensor to vanish.}
\label{fig:null-quadric-dichotomy}
\end{figure}

In $d = 4$, the splitting $\OG(2,4) \cong \PP^1_\alpha \sqcup \PP^1_\beta$ of
Remark~\ref{rem:4d-contrast} (Figure~\ref{fig:null-quadric-dichotomy}) mirrors
the chiral decomposition of the four-dimensional Weyl module into
$S^2_0(\Lambda^2_+) \oplus S^2_0(\Lambda^2_-)$; Kruglikov and
Morozov~\cite[\S 2 and \S 4.2, Remark~4]{KM14} related the six
Doubrov--Ferapontov normal forms~\cite{DF10} to Petrov--Segre types and pencils
of conics. No such chiral splitting exists for $d \ge 5$, so nondegenerate
two-flat equations collapse to the Cayley pencil $P_{c,J} = 0$ and then to
linear equations.

\begin{remark}[Five-dimensional computational cross-check \textup{(computation)}]
As an independent check of Theorem~\ref{thm:twoflat} at $d = 5$, we screened
$87{,}881$ sparse five-dimensional SMA polynomials ($42{,}011$ and $45{,}870$
randomised trials across two families) for two-flatness over a prime field.
The screen returned $98$ nondegenerate two-flat candidates. Every candidate was
certified over $\Q$ via an explicit matrix in $\Sp(10,\Q)$ and an exact
Pl\"ucker pullback identity in $\Lambda^5(\Q^{10})$ to lie in either the linear
orbit $\{\tr U = 0\}$ ($42$ equations) or the determinant orbit $\{\det U = 1\}$
($56$ equations).
\end{remark}

\section{Degenerate symbols of rank at least five: raw-\texorpdfstring{$C^3$}{C3} linearisability and rank constancy}
\label{sec:degenerate}

Theorem~\ref{thm:unconditional} uses invertibility of $G$ both for
Kulkarni--Nomizu inversion (Lemma~\ref{lem:intrinsic-2nd}) and for the $C^4$
prolongation ODE (Theorem~\ref{thm:twoflat}\textup{(i)}). Here we outline the
inverse-free, raw-$C^3$ proof of Theorem~\ref{thm:degenerate-gt} for every
symbol rank $\rank G(p) \ge 5$, together with explicit sharpness controls
(Figure~\ref{fig:degenerate-shear}).

\subsection{Quadric vanishing with radicals and inverse-free \texorpdfstring{$(S,C)$}{(S,C)} reconstruction}

For any possibly singular $G \in \Sym_d(\K)$ over a field $\K$ of
characteristic $0$, the null cone $\mathcal{N}_G := \{x \in \K^d : \langle x, x\rangle_G = 0\}$
automatically contains the radical $\ker G$.

\begin{lemma}[Quadric vanishing with radicals and rank-$5$ orthogonal null vanishing]
\label{lem:deg-quadric-null}
Let $G \in \Sym_d(\K)$ be symmetric (possibly singular).
\begin{enumerate}[label=\textup{(\roman*)}]
\item Suppose $G$ admits a normalised hyperbolic pair $u, v \in \K^d$ with
$\langle u,u\rangle_G = \langle v,v\rangle_G = 0$ and $\langle u,v\rangle_G = 1$
(over $\C$ this holds whenever $\rank G \ge 2$, and extends to a hyperbolic
frame $(u,v,w)$ whenever $\rank G \ge 3$). Then every $A \in \Sym_d(\K)$
vanishing as a quadratic form on $\mathcal{N}_G$ is a scalar multiple of $G$.
Moreover, $\mathcal{N}_G$ spans $\K^d$, and $\{x x^\top : x \in \mathcal{N}_G\}$
spans $\ker L_G = \{Z \in \Sym_d(\K) : \tr(GZ) = 0\}$ (already on a single
affine null chart).
\item Over $\C$, if $\rank G \ge 5$ and $(H, \mathcal{T})$ satisfies the
cleared five-term identity $P \equiv 0$ of~\eqref{eq:five-term} on
$\mathcal{N}_G^3$, then $H(x x^\top, y y^\top) = 0$ for every $G$-orthogonal
null pair $(x, y) \in \mathcal{N}_G^2$, including pairs meeting $\ker G$.
\end{enumerate}
\end{lemma}

\begin{proof}[Proof outline]
For~\textup{(i)}, write $\K^d = \operatorname{span}(u,v) \oplus \{u,v\}^\perp$.
Testing $A$ on the null curves
$u + t w - \tfrac{1}{2} t^2 \langle w, w\rangle_G v$ (and with $u, v$ swapped)
forces $A(u,w) = A(v,w) = 0$ and $A(w,w) = A(u,v)\langle w,w\rangle_G$ for all
$w \perp \{u,v\}$ (including $w \in \ker G$), so $A = A(u,v)\,G$. Spanning of
$\ker L_G$ by $\{x x^\top : x \in \mathcal{N}_G\}$ follows by trace duality.

For~\textup{(ii)}, factor $G = \pi^\top M \pi$ with $M \in \Sym_r(\C)$
invertible ($r = \rank G \ge 5$) and $\pi : \C^d \to \C^r$. Whenever
$(x, y) \in \mathcal{N}_G^2$ is $G$-orthogonal with $(\pi x, \pi y)$ linearly
independent, a linear graph lift transports $(x, y)$ into the nondegenerate
$r$-dimensional setting, where Lemma~\ref{lem:og2-irred} gives
$H(x x^\top, y y^\top) = 0$. Polynomial specialisation extends this to the
boundary where $\pi x, \pi y$ are linearly dependent, covering all radical
directions.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzcd}[column sep=4.6em, row sep=2.8em]
  \begin{array}{c}\text{Raw } C^3 \text{ germ } F=0\\ \rank G(p) \ge 5\end{array}
    \arrow[r, "\text{cleared 5-term GT}"]
    \arrow[d, "\R^d = V_{\mathrm{nd}} \oplus \ker G(p)"']
  & H(x,y) = 0 \text{ on } \mathcal{N}_G^{\perp}
    \arrow[d, "{\text{inverse-free }(S,C)}"] \\
  \begin{array}{c}\text{constant shear } S_0 \in \Sym_d(\R)\\ \rank G(u) \equiv \rank G(p)\end{array}
  & \begin{array}{c}G(u) = A(u)^{-\top} G(p)\,A(u)^{-1}\\ A(u) := I + S_0(u-p)\end{array}
    \arrow[l, "\text{Riccati ODE}"']
\end{tikzcd}
\caption{Inverse-free linearisation diagram for degenerate symbols of rank $r = \rank G(p) \ge 5$ (Theorem~\ref{thm:degenerate-gt}). Null triples engaging $\ker G(p)$ force $H$ to vanish on all $G$-orthogonal null pairs, uniquely reconstructing the $C^1$ Riccati data $(S,C)$ without $G^{-1}$ and integrating to a single constant real symmetric shear $S_0$ that preserves $\rank G(u)$ locally. At $r = 4$ the reconstruction fails and the second heavenly cylinder escapes (Proposition~\ref{prop:sharpness}\textup{(ii)}).}
\label{fig:degenerate-shear}
\end{figure}

\begin{proposition}[Inverse-free bidegree-$(2,2)$ reconstruction]
\label{prop:deg-recon}
Let $G \in \Sym_d(\C)$ be symmetric with $\rank G \ge 5$, and let $H$ be a
symmetric bilinear form on $\Sym_d(\C)$ with $H(x x^\top, y y^\top) = 0$ on all
$G$-orthogonal null pairs $(x, y) \in \mathcal{N}_G^2$. Then there exists a
\emph{unique} pair $(S, C) \in \Sym_d(\C)^2$ such that for all $x, y \in \C^d$,
\begin{equation}
\label{eq:hSC}
 H(x x^\top, y y^\top) = h_{S,C}(x, y)
 := -2\langle x, y\rangle_G \langle x, y\rangle_S
    + \langle x, x\rangle_G \langle y, y\rangle_C
    + \langle y, y\rangle_G \langle x, x\rangle_C.
\end{equation}
Moreover, $(S, C)$ is given by explicit finite linear combinations of rank-one
evaluations of $H$ determined by a fixed nondegenerate triple $(a, b, c)$, with
no division by $\det G$. When $G$ and $H$ are real, conjugation uniqueness
yields $S, C \in \Sym_d(\R)$.
\end{proposition}

Equation~\eqref{eq:hSC} matches the rank-one evaluation of~\eqref{eq:H-decomp}
with $B = C$ and $S \mapsto -S$, so $S$ directly parametrises the shear
$u \mapsto (u-p)(I + S(u-p))^{-1}$.

\subsection{The five-term symbol Riccati identity and closed-form shear integration}

Polarising~\eqref{eq:hSC} along $Z \in \Sym_d(\K)$ gives the symbol differential
\begin{equation}
\label{eq:symbol-diff}
 dG[Z] = -S Z G - G Z S + \tr(C Z)\,G + \tr(G Z)\,C,
\end{equation}
whose final term vanishes on tangent variations $Z \in \ker L_G$. Varying
$h_{S,C}(x, y)$ along $Z = z z^\top$ ($z \in \mathcal{N}_G$) and substituting
into the cleared five-term polynomial $P$ of~\eqref{eq:five-term} produces an
exact inverse-free identity:

\begin{proposition}[Symbol Riccati identity and tangent PDE]
\label{prop:symbol-riccati}
Fix $G, S, C, \sigma, dC \in \Sym_d(\K)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Suppose $H$ satisfies~\eqref{eq:hSC} and the third jet
$\mathcal{T}(x x^\top, y y^\top, z z^\top)$ equals the variation of
$h_{S,C}(x, y)$ under $(dG[z z^\top], \sigma, dC)$ from~\eqref{eq:symbol-diff}.
Then for every $(x, y, z) \in \mathcal{N}_G^3$,
\begin{equation}
\label{eq:five-term-riccati}
 P(x, y, z) = 2\,\langle x, z\rangle_G\,\langle y, z\rangle_G\,\langle x, y\rangle_G^2\,
   \big\langle x,\,(\sigma + S z z^\top S)\,y\big\rangle.
\end{equation}
In particular, $C$ and $dC$ cancel identically.
\item Over $\C$, if $\rank G \ge 3$ and $P \equiv 0$ on $\mathcal{N}_G^3$, then
for every $Z \in \Sym_d(\C) \cap \ker L_G$,
\begin{equation}
\label{eq:riccati-pde}
 dS[Z] = -S Z S, \qquad dG[Z] = -S Z G - G Z S + \tr(C Z)\,G.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}[Proof outline]
Expanding the mixed Hessians in~\eqref{eq:five-term} via~\eqref{eq:hSC} yields
the polynomial identity~\eqref{eq:five-term-riccati}. When $P \equiv 0$ on
$\mathcal{N}_G^3$, cancelling $2 r s t^2$ shows that
$dS[z z^\top] + S z z^\top S$ vanishes as a bilinear form on $\mathcal{N}_G$.
For $\rank G \ge 3$, Lemma~\ref{lem:deg-quadric-null}\textup{(i)} gives
$dS[z z^\top] = -S z z^\top S$ for all $z \in \mathcal{N}_G$, and spanning of
$\ker L_G$ by $\{z z^\top : z \in \mathcal{N}_G\}$ extends~\eqref{eq:riccati-pde}
to all $Z \in \Sym_d(\C) \cap \ker L_G$.
\end{proof}

Crucially,~\eqref{eq:riccati-pde} integrates in closed form along any $C^1$
curve in the zero locus without inverting $G$:

\begin{proposition}[Pathwise Riccati integration, rank constancy, and shear linearisation]
\label{prop:riccati-int}
Let $V, S, G : [0, b] \to \Sym_d(\R)$ be $C^1$ curves with $V(0) = 0$,
$V'(t) = Z(t) \in \ker L_{G(t)}$, and $N(t) := I + S_0 V(t)$ invertible on
$[0, b]$ (where $S_0 := S(0)$), satisfying
\[
 S'(t) = -S(t)\,Z(t)\,S(t), \qquad
 G'(t) = -S(t)\,Z(t)\,G(t) - G(t)\,Z(t)\,S(t) + a(t)\,G(t)
\]
for a continuous scalar function $a : [0, b] \to \R$. Set
$\lambda(t) := \exp\!\big(\int_0^t a(s)\,ds\big) \neq 0$. Then for every
$t \in [0, b]$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $S(t) = N(t)^{-1} S_0$;
\item $N(t)\,G(t)\,N(t)^\top = \lambda(t)\,G(0)$, and hence
$\rank G(t) = \rank G(0)$;
\item $\tr\!\big(G(0)\,V(t)(I + S_0 V(t))^{-1}\big) = 0$.
\end{enumerate}
\end{proposition}

\begin{proof}
Setting $W(t) := N(t) S(t) - S_0$ gives $W(0) = 0$ and
$W'(t) = -W(t) Z(t) S(t)$, a homogeneous linear ODE with continuous
coefficients, so $W \equiv 0$, proving~\textup{(i)}. Using $N S = S_0$ and its
transpose $S N^\top = S_0$, differentiating $Q(t) := N(t) G(t) N(t)^\top$
cancels both $S Z G$ and $G Z S$ terms identically, leaving
$Q'(t) = a(t)\,Q(t)$ with $Q(0) = G(0)$, so $Q(t) = \lambda(t)\,G(0)$. Since
$N(t)$ is invertible and $\lambda(t) \neq 0$, congruence preserves rank,
giving~\textup{(ii)}. Finally, the symmetric shear
$\Phi_{S_0}(V) := V(I + S_0 V)^{-1}$ has derivative
$\frac{d}{dt}\Phi_{S_0}(V(t)) = N(t)^{-\top} Z(t) N(t)^{-1}$, so by~\textup{(ii)}
\[
 \frac{d}{dt}\tr\!\big(G(0)\,\Phi_{S_0}(V(t))\big)
 = \tr\!\big(G(0)\,N(t)^{-\top} Z(t) N(t)^{-1}\big)
 = \lambda(t)^{-1}\tr\!\big(G(t)\,Z(t)\big) = 0,
\]
and vanishing at $t = 0$ yields~\textup{(iii)}.
\end{proof}

\subsection{Raw-\texorpdfstring{$C^3$}{C3} germ globalisation and sharpness controls}

\begin{proof}[Proof outline of Theorem~\ref{thm:degenerate-gt}]
We proceed in three steps.
\begin{enumerate}[label=\textbf{Step~\arabic*.}]
\item \emph{Rank persistence and $C^1$ coefficient lift.} By continuity of $G$
and lower semicontinuity of matrix rank (via a fixed maximal invertible minor),
$\rank G(u) \ge \rank G(p) \ge 5$ on an open neighbourhood $U_1 \ni p$. At each
symmetric zero $u \in U_1$, Lemma~\ref{lem:deg-quadric-null}\textup{(ii)} and
Proposition~\ref{prop:deg-recon} supply unique real symmetric $(S(u), C(u))$.
Inverting the injective rank-one probe formulas on $H(u) \in C^1$ lifts
$(S, C)$ to $C^1$ real symmetric fields on an open neighbourhood $W \ni p$
agreeing with the GT reconstruction on $\{F = 0\} \cap W \cap \Sym_d(\R)$.
\item \emph{Raw-$C^3$ tangent Riccati PDE.} Differentiating~\eqref{eq:hSC}
along any $C^1$ curve in $\{F = 0\} \cap W \cap \Sym_d(\R)$ and complexifying
tangent directions shows that the raw third jet satisfies
Proposition~\ref{prop:symbol-riccati}, giving~\eqref{eq:riccati-pde} with
$a(t) = \tr(C(\gamma(t))\gamma'(t))$.
\item \emph{Implicit-function paths and germ equality.} Pick
$N \in \Sym_d(\R)$ with $dF_p(N) = 1$ (using $\rank G(p) \ge 5 > 0$) and shrink
$W$ so $I + S_0(u - p)$ is invertible ($S_0 := S(p)$). By the implicit function
theorem, every nearby symmetric zero $u$ joins to $p$ by a $C^1$ path in
$\{F = 0\} \cap W \cap \Sym_d(\R)$; Proposition~\ref{prop:riccati-int} then
yields $\rank G(u) = \rank G(p)$ and $\{F = 0\} \subseteq \{Q = 0\}$ near $p$,
where $Q(u) := \tr(G(p)(u - p)(I + S_0(u - p))^{-1})$. Since $F$ and $Q$ are
$C^1$ with $F(p) = Q(p) = 0$ and $dF_p(N) = dQ_p(N) = 1$, a second application
of the implicit function theorem upgrades this to $F(u) = 0 \iff Q(u) = 0$ on
$V \cap \Sym_d(\R)$ for an open neighbourhood $V \ni p$ in $M_d(\R)$.\qedhere
\end{enumerate}
\end{proof}

\begin{proposition}[Sharpness controls at rank~$5$ and rank~$4$]
\label{prop:sharpness}
Neither the Gibbons--Tsarev hypothesis nor the threshold $\rank G(p) \ge 5$ in
Theorem~\ref{thm:degenerate-gt} can be relaxed:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Rank-$5$ failure without GT.} On $\Sym_6(\R)$,
$F(U) = 2 u_{13} + 2 u_{24} + u_{55} + u_{16}^2 = 0$
has $\rank G(U) \equiv 5$ (radical $\langle e_6\rangle$ at $0$), yet fails
$P_0 = 0$ on the rational null triple $x = (1,0,0,0,0,1)^\top$,
$y = (1,1,0,0,0,1)^\top$, $z = (1,-1,1,1,0,1)^\top$, where
$P_0(x,y,z) = -2 \neq 0$ (engaging the radical).
\item \emph{Rank-$4$ heavenly non-linearisability.} For every $k \ge 1$
($d = k + 4$), the second heavenly cylinder
$F(U) = 2 u_{13} + 2 u_{24} + u_{11} u_{22} - u_{12}^2 = 0$
on $\Sym_{k+4}(\R)$ has $\rank G(U) \equiv 4$ and passes $P_U \equiv 0$ on all
null triples (including radicals), since $P_U = -\tfrac{1}{2}\Psi^2$ with
$2\Psi(x,y,z) = \langle z,z\rangle_G(x\wedge y)^2 + \langle x,x\rangle_G(y\wedge z)^2 + \langle y,y\rangle_G(x\wedge z)^2$
($x \wedge y := x_1 y_2 - x_2 y_1$). Yet at $U = 0$,
$H(e_1 e_1^\top, e_2 e_2^\top) = 1 \neq 0$ on the $G(0)$-orthogonal null pair
$(e_1, e_2)$, obstructing two-flatness and linearisation.
\end{enumerate}
\end{proposition}

\section{Open problems}
\label{sec:open}

\begin{problem}[Degenerate higher-dimensional Hirota equations of low symbol rank $r \le 4$]
\label{prob:low-rank}
Theorem~\ref{thm:degenerate-gt} resolves the degenerate-symbol classification
at and above the sharp threshold $\rank G(p) \ge 5$ (Proposition~\ref{prop:sharpness}\textup{(ii)}).
Classify integrable dispersionless Hirota equations in dimensions $d \ge 5$ in
the complementary low-rank regime $\rank G \le 4$, which contains the
rank-$4$ heavenly cylinders, the six-dimensional degenerate second heavenly
equation, and the eight-dimensional general heavenly
equation~\cite{FKN21,BFKN20}.
\end{problem}

\begin{problem}[Complete algebraic classification of four-dimensional SMA equations]
\label{prob:4d-algebraic}
Give a direct, computer-free prolongation proof in dimension $n = 4$ showing
how third- and fourth-order half-flatness on the $42$-dimensional primitive
Pl\"ucker space $\Lambda^4_0 \C^8$ determine the higher jets from a pure
half-Weyl $2$-jet $M \in S^2_0(\Lambda^2_\pm)$, recovering the six
Doubrov--Ferapontov normal-form types~\cite{DF10} purely algebraically.
\end{problem}

\begin{problem}[Direct analytic travelling-wave inheritance for quasilinear systems]
\label{prob:tw-inheritance}
For general higher-dimensional quasilinear systems beyond the Hirota class
(where Remark~\ref{rem:pullback} does not directly apply to a single scalar
residual), determine directly whether every generic four-dimensional
travelling-wave reduction $U = p + A^\top V A$ of a system admitting
$(d-2)N$-parameter families of $N$-component hydrodynamic reductions inherits
integrability by hydrodynamic reductions (cf.~\cite{Cal21}).
\end{problem}


\end{document}